\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=217mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,booktabs}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={Sharp format thresholds and computable equivalence for ordinary and special-linear tensor isomorphism},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Computable fields, quadratic norms and Galois cohomology},
bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Pos}{\operatorname{Pos}}
\newcommand{\ConjLang}{\operatorname{And}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp format thresholds and computable equivalence for ordinary and special-linear tensor isomorphism\par}
\medskip
{\color{sea}\rule{.32\linewidth}{0.8pt}}
\end{center}
\begin{abstract}
Over one computably ordered field of characteristic zero with effective polynomial factorization, ordinary three-tensor isomorphism is decidable exactly when the smallest dimension is at most two. With determinant one in every slot the threshold is one. Every fixed format above its threshold gives a computably enumerable complete decision problem. For ordinary comparison at side three, one integer entry varies in a symmetric cube against a fixed target. For determinant-one comparison at side two, all inputs in the reduction lie in one explicitly parametrized ordinary orbit.

We construct such fields both with relatively algebraically closed rational constants and algebraic over the rationals. In the first construction we compute the exact many-one degree of conic solubility and of the entire special-linear two-cube problem. In the second, arbitrary tensor transporters are controlled by positive formulas in the enumerated set defining the field. Over one such field the many-one degrees increase strictly along an infinite sequence of fixed cube sizes. For a pair of direct sums of the ternary forms used here, we determine the least number of summands needed to realize disjunction across a family of fields.

With unrestricted dimensions, over every computably presented field, a computable bijection from ordinary to special-linear instances preserves the answer over every extension field at once. This last result permits exponential growth of dimensions.
\end{abstract}
\begingroup
\endgroup

\section[Two thresholds]{Two thresholds for the same orbit problem}\label{intro}
A $2\times2\times2$ tensor can have an explicitly known ordinary change of basis to a fixed tensor, yet the question whether it admits one with all three determinants equal to one can be undecidable. The field can even support an algorithm for factoring every univariate polynomial. We determine what happens one dimension higher and what remains of this distinction when the format can grow.

For a field $k$ and a positive format $\mathbf n=(n_1,n_2,n_3)$ write $G_{\mathbf n}(k)$ for the decision problem on pairs $T,T'$ of scalar trilinear forms on the three coordinate spaces. The condition is
\begin{equation}\label{eq:comp}
 T'(g_1x_1,g_2x_2,g_3x_3)=T(x_1,x_2,x_3),
 \qquad g_j\in\GL_{n_j}(k).
\end{equation}
For $S_{\mathbf n}(k)$ require $g_j\in\SL_{n_j}(k)$. The slots are ordered. Write $G_n,S_n$ when all three sides are $n$, and $G,S$ for the problems in which the dimensions are part of the input. On cubes we will also specify when a single substitution $g_1=g_2=g_3$ suffices.

\begin{thm}[Sharp thresholds]\label{th:main}
There is a computably presented ordered field $F$ of characteristic zero, with effective univariate polynomial factorization, satisfying the following classification for $s=\min_j n_j$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Decision & Decidable & c.e.\ complete\\
\midrule
$G_{\mathbf n}(F)$ & $s\le 2$ & $s\ge 3$\\
$S_{\mathbf n}(F)$ & $s=1$ & $s\ge 2$\\
\bottomrule
\end{tabular}
\end{center}
Decidability is uniform in the indicated formats, with arbitrary entries of $F$. Completeness holds at each individual format, under computable many-one reductions. One can require $\Q$ to be relatively algebraically closed in $F$. Alternatively one can require $F$ to be algebraic over $\Q$.
\end{thm}

The two constructions have different sources of effectiveness. In the first, adjoining $i=\sqrt{-1}$ makes the ambient field purely transcendental over $\Q(i)$. In the second, the field is a union of totally real number fields in which a chosen pattern of splitting at the finite places persists. In both cases we use positive rational integers $m$ for which deciding whether $m=x^2+y^2$ is as hard as the halting problem.

\begin{thm}[Restrictions on the hard inputs]\label{th:small}
For the fields of Theorem~\ref{th:main} the following assertions hold.
\begin{enumerate}
\item For $G_3$ one integer entry varies against a fixed target. The forms are symmetric, concise and indecomposable even over the algebraic closure. On these pairs the answer is unchanged by requiring the same determinant-one map in all three slots.
\item For $S_2$ the source and the fixed target have rational entries and lie in one ordinary orbit, with an explicit ordinary comparison. Clearing denominators gives integer pairs.
\item For $G$ on zero-one arrays with shortest side three, the two arrays can differ in one bit, with at most three ones in every displayed matrix slice in the third direction.
\end{enumerate}
Each restriction still gives c.e.\ completeness. All the pairs used for hardness in these assertions become equivalent under the indicated action after the same quadratic extension $F(i)/F$.
\end{thm}

The distinction in part 2 is arithmetic. The two coefficient lists arise from multiplication in the same quadratic field, in bases with prescribed determinants. Its multiplicative norm measures the freedom to adjust these determinants. To obtain part 1 we place the norm inside a cubic with a distinguished linear factor. The exponent three in one coefficient gives a determinant correction valid over the original field.

\subsection{Degrees and dimensions}
A set is computably enumerable, abbreviated c.e., if a program can enumerate its members. We write $P\le_m Q$ if a total computable map sends each input for $P$ to one for $Q$ with the same truth value. We write $\equiv_m$ for the resulting equivalence and $<_m$ for strict comparison. The use of one output instance, without querying the target, matters here.

For a c.e.\ set $A\subseteq\N$ let $\ConjLang(A)$ be the language of true finite conjunctions of tests $e\in A$ and Boolean constants. Let $\Pos(A)$ also allow disjunction, with arbitrary finite nesting. There are no negated tests. A conjunction can be expressed as a bit and a finite set $U$, requiring bit one and $U\subseteq A$. Both languages are c.e.\ and have the Turing degree of $A$. A Turing reduction may ask and combine several questions with access to their answers.

\begin{thm}[Two realizations of degrees]\label{th:degree}
Uniformly from an enumeration of $A$ one can construct the following two ordered computable fields with effective factorization.
\begin{enumerate}
\item For a field $F_A$ regular over $\Q$ one has
\[
 S_2(F_A)\equiv_m
 \{\text{nonsingular plane conics with an } F_A\text{-point}\}
 \equiv_m \ConjLang(A).
\]
The same degree is realized by the ordinary symmetric integer family of Theorem~\ref{th:small}(1), using all nonzero integer parameters.
\item For a field $K_A$ algebraic over $\Q$ one has
\[
 S_2(K_A)\equiv_m\ConjLang(A),\qquad
 G(K_A)\equiv_m S(K_A)\equiv_m\Pos(A).
\]
The last degree also holds for simultaneous general or special linear substitution on symmetric cubes.
\end{enumerate}
There is a choice of $A$ in part 2 and an increasing sequence of fixed sides starting with $2,6$ such that the two independent-action degrees at each side are both strictly below both degrees at the next side.
\end{thm}

A bounded set of formats can therefore fail to suffice for the unrestricted problem under many-one reductions. An enumerated set yielding this hierarchy differs from the complete set used for Theorem~\ref{th:main}. For a c.e.\ complete set every c.e.\ decision reduces to a single membership test.

\begin{thm}[Computable equivalence with change of format]\label{th:equiv}
Over every computably presented field $k$ there is a computable bijection $b$ between ordinary and special-linear instance sets with computable inverse such that for each pair $z$ over $k$ and every extension $L/k$,
\[
 G_z(L)=S_{b(z)}(L).
\]
Here subscripts on answers denote instances and the values are bits. The two underlying translations, before forming a bijection, take any fixed format to a fixed format and work over arbitrary fields.
\end{thm}

This last statement applies to both families in Theorem~\ref{th:degree}. The reverse translation uses exterior powers, which can have exponential dimension. No polynomial-time reduction on unrestricted dense tensors follows.

\subsection{Plan of proof}
We give the algebra of the small formats first. Section~\ref{pencils} treats ordinary pencils. Sections~\ref{mult}--\ref{pad} give orbit tests over the ground field. The first field construction and the algorithm for arbitrary conics appear in Sections~\ref{field}--\ref{conic}. Section~\ref{binary} gives the binary restriction. Sections~\ref{markers}--\ref{torsor} treat arbitrary computable fields, including those of positive characteristic. The second field construction occupies Sections~\ref{change}--\ref{hier}. It uses the description of Galois cohomology of reductive groups by Borovoi and Kaletha \cite{BK}. Section~\ref{minimal} returns to the first construction to determine the cost of realizing disjunction by direct sums.

\section[Context]{Arithmetic, algorithms and the choice of field}\label{context}
\subsection{Small tensors and classical invariants}
Matrix pencils give a uniform source of positive results. Kronecker's description of strict equivalence reduces a pencil to its singular indices and elementary divisors. We use the homogeneous version in Friedland \cite{Friedland}. The additional $\GL_2$ moves the generalized eigenvalues by a common projectivity. The special case of $m\times2\times2$ arrays was treated explicitly by Belitskii, Bershadsky and Sergeichuk \cite{BBS} outside characteristic two. Already in that classification one sees a parameter modulo squares. The ordinary small array classification in our argument serves as an effective input to the comparison with determinant constraints.

Bhargava's work on integral cubes \cite{Bhargava} and the field interpretation and twists studied by Gan and Savin \cite{GS} connect low-dimensional orbits with quadratic and cubic algebras. In a different direction, linear equivalence and simultaneous congruence of multilinear maps are compared by Belitskii, Futorny, Muzychuk and Sergeichuk \cite{BFMS}. We need to track an actual determinant in the supplied bases. We include the calculation using multiplication in an arbitrary two-dimensional unital quadratic algebra. It also treats repeated roots, imperfect fields in characteristic two and tensors with a nonzero radical. The point of the resulting formula is that it specifies an exact decision problem with just two norm equations and, in characteristic two, a possible extra root test.

Integer entries in Theorem~\ref{th:small} refer only to coefficients. The changes of basis are taken over $F$. Arithmetic equivalence with integral changes of basis is a different decision, in the setting of arithmetic orbit algorithms \cite{GrunewaldSegal}. Likewise even the order in which one permits fields or sizes to vary matters. For instance, at any fixed finite field a finite search decides \eqref{eq:comp} in every format. Over an algebraically closed computable field a polynomial ideal test decides the problem, since one can encode invertibility with an extra variable. In the examples below the coefficients in many hard arrays belong to $\Q$, while extending the scalars from $\Q$ to a particular ordered field changes the answer. None of our undecidability theorems gives undecidability of either tensor problem over $\Q$.

There is a direct antecedent for the ternary construction. Ganz \cite[Theorem~6.1, pp.~37--38]{RationalTI} gives a conic test by comparison of concise $3\times3\times3$ tensors under either independent action over \emph{every} field of characteristic different from two. The paper also studies thresholds over $\Q$. In Section~\ref{cubic} we identify our symmetric representatives explicitly within that earlier family under ordinary changes of basis. We use a common determinant-one substitution on the symmetric forms, a fixed target with one varying source entry, and fields on which the ensuing norm test is undecidable. We make no priority claim for encoding conic solubility in a three-cube.

\subsection{Changes of the comparison problem}
Futorny, Grochow and Sergeichuk \cite{FGS} reduce systems of tensors to three-tensors. The complexity of these and related reductions, including reductions with controlled increase in dimension, is developed by Grochow and Qiao \cite{GQ,GQlinear}. We supply a direct construction to specify the maps used under subsequent extensions. We make no priority claim for the principle of encoding several tensors on overlapping spaces. The distinction we need is between a deduction made using a computable change of format and one that gives a bound efficient in dense input length.

Chen, Grochow, Qiao, Tang and Zhang \cite[Question~1.9]{CGQTZ} pose a polynomial-time reduction question for the special and general linear groups. Theorem~\ref{th:equiv} gives a computability statement in both directions. One direction admits an elementary polynomial construction. The cost of the other is discussed explicitly in Section~\ref{translate}. The bijection itself comes from matching unused inputs in both directions, in the spirit of computable isomorphism theorems \cite{Myhill,Rogers}. Recording all scalar extensions is essential for applications to point existence, where preserving a single truth value would discard most of the information.

\subsection{Effectiveness and norm equations}
We use a computable presentation in the sense of effective field theory \cite{FS,Rabin}. The domain has decidable syntax, equality is decidable, and field operations and the constants are computable. Equivalent descriptions using names from a decidable domain with decidable equality can be normalized to first representatives. Effective factorization means that the full list of monic irreducible factors of a given nonzero univariate polynomial, with multiplicities and the leading scalar, can be computed. For an infinite computable field this factorization condition amounts to a splitting algorithm, which decides reducibility. Indeed, one can then search for factors of a reducible polynomial by enumeration and recurse on degree. For comparisons with the problems of automorphism orbits of field elements and extensions of embeddings see \cite{MS,HMM}. Our changes of basis are linear over the given field and never move its elements by a field automorphism. A computable order refers to a distinguished ordering with a decidable positive cone. It is consistent for the field to have other orderings. The choice of ordering is useful for proving lower bounds even when no inequalities occur in the tensor problem.

The existence of roots of univariate polynomials and the existence of points on positive-dimensional varieties are different issues. In particular, a prior construction in \cite[\S5, Theorem~5.2]{Frontier} uses real places of an algebraic field to encode a c.e.\ set with a decidable root set. Its test involves $y^2=p_n$ together with $y=x_1^2+x_2^2$. Our first field construction instead keeps the rational constants relatively algebraically closed and uses the single norm equation $x^2+y^2=p_n$. Our second construction keeps every number field in the tower totally real and uses local conditions at \emph{finite} primes. The two upper reductions concern inputs with arbitrary coefficients from the field. This requires an algorithm for the field elements appearing in any proposed comparison.

The interpretation of conic splitting in terms of norms is classical \cite{GSz,Voight}. Amitsur's theorem on generic splitting fields \cite{Amitsur,GSz} explains why passage to the function field of a conic kills precisely the cyclic subgroup generated by its class in the Brauer group. Iterating gives the span of the defining classes for finite products. In the setting of Section~\ref{field} we will need to decide membership in this span as the list grows, with no test of when an index is permanently absent. Our elementary reduction for conics over rational function fields uses the method of van Hoeij and Cremona \cite{HC}. The infinite union requires an additional argument. After passage to a quadratic extension, specialization disposes of the unused transcendental variables. The descent problem, in contrast, retains information about those variables through the norms of Laurent monomials. This distinction yields a finite conjunction even on arbitrary conic inputs.

\subsection{Connected and disconnected comparison spaces}
Over a number field the obstruction to a rational point on a torsor under a connected linear algebraic group can have a genuinely global part. The classical treatments in \cite{SerreGC,PR,Bor98} and the explicit restriction maps of \cite{BK} allow one to analyze how the obstruction changes upon extension. The period and index of cohomology classes and the use of transfer in this problem are studied in \cite{BorPower,BorPeriod}. We spell out the divisibility and disjointness argument we need. In our field construction these sufficient conditions occur eventually for every fixed splitting field. Computing a bound for when a given torsor becomes trivial is unnecessary.

A disconnected stabilizer introduces a new issue. One must determine which of the finitely many components can contain points at any future stage. An effective stabilization of the action on those components changes the decision to a finite \emph{disjunction} of connected questions. Conversely block permutations of certain symmetric forms implement disjunctions. This gives the matching upper and lower comparisons in Theorem~\ref{th:degree}(2).

\subsection{Encoding conventions}
All tensors and matrices in this paper are explicit finite arrays with bases. For the uniform computability assertions, use codes of finite strings with length and symbol order fixed. Malformed inputs may be declared negative. Every displayed class of problems with unrestricted inputs has effective positive and negative examples. If the problem is a restriction, hardness means that every output of the reduction satisfies the restriction. A decision on the promised pairs would decide the reduced language. A c.e.\ upper bound can be read on the displayed parametrizations, or as the restriction of a semidecision to these pairs.

For a tensor $T$, let $R_i(T)$ be the kernel of contraction in slot $i$. These subspaces are computed by ordinary linear equations. The tensor is \emph{concise} when all $R_i(T)$ are zero. The form descends canonically to the product of the three quotient spaces. Each comparison carries each radical to its counterpart, and induces a comparison of the quotient forms. Conversely, if the corresponding dimensions agree, any such ordinary comparison lifts by choosing linear sections and isomorphisms on the radicals. The block from a section into a target radical is arbitrary. In particular if a slot has nonzero radical, an arbitrary determinant on its quotient can be corrected to one on the full slot without changing the tensor or the maps in other slots.

We always have the c.e.\ upper bound for comparison over a computable field. Enumerate all triples of matrices and check invertibility, the tensor identities on basis vectors, and any required determinant equations. This also works for a common substitution. We use the c.e.\ completeness of a halting set in the usual sense \cite{Rogers,Soare}. All field constructions from an enumeration can use a stage count with bounded simulation. In particular the constructions remain effective if the enumeration is finite or empty.

\section[Ordinary pencils]{Decidability through matrix pencils}\label{pencils}
\begin{prop}\label{pr:pencil}
Over any computable field of characteristic zero with effective univariate polynomial factorization, $G_{\mathbf n}$ is uniformly decidable for $\min_j n_j\le 2$.
\end{prop}
\begin{proof}
A one-dimensional side gives matrix rank. For a side of length two form the homogeneous pencil $xM+yN$. Invertible row and column changes give strict equivalence, while the remaining basis change substitutes the two variables. By Kronecker's classification \cite[Theorem~2.1.7]{Friedland}, strict equivalence is decided by the homogeneous invariant factors up to constants, together with the left and right minimal indices.

Compute these factors by dividing successive gcds of minors, starting at one and stopping at the normal rank. For each degree $j$ solve the linear system for homogeneous polynomial vectors annihilated on the right. The dimension is $\sum_\nu\max(0,j-\nu+1)$ over the right minimal indices, since a singular block contributes the multiples of its degree-$\nu$ generator. First differences starting from dimension zero in degree minus one count the indices up to $j$. Stop once their number equals the right nullity over the rational function field. Transpose for the other side. Substitution preserves these dimensions and acts on the invariant factors by the same substitution.

It remains to compare configurations of projective roots, colored by their multiplicity vectors in the ordered list of factors. Keep degrees and include infinity. Work in a common finite splitting field. It can be found effectively by removing repeated roots from the combined affine product, then searching simple extensions for all its distinct roots. The search enumerates irreducible polynomials and root tuples together. Factorization decides irreducibility and the primitive element theorem ensures termination in characteristic zero.

For at least three distinct points try each color-preserving bijection. Three images specify a unique projectivity. Verify the other images and normalize a nonzero matrix entry to one, after which descent is coordinate membership in the ground field in the chosen extension basis. A singleton is rational and an empty configuration needs no test beyond the invariant data. Two rational points can be sent to two rational points in either order. For a nonrational pair, conjugacy forces a quadratic extension. Its field must coincide with the one generated by the other pair inside the common splitting field. Test this by linear algebra. It suffices since a desired image $\beta$ of a root $\alpha$ then has the form $a+b\alpha$ with $b\ne0$ over the ground field, and this affine map respects conjugation. This proves the claimed decidability with no time bound.

\end{proof}

Here are details about the treatment of multiple and infinite roots. At normal rank $r$ the pencil has determinantal divisors $D_1,\ldots,D_r$, where $D_j$ denotes the greatest common divisor of all $j$-minors in $k[x,y]$. With $D_0=1$, the list to compare consists of $D_j/D_{j-1}$. The units in this computation are scalars. These operations can be implemented by extracting the common power of $y$, factoring after setting $y=1$, and homogenizing again. Thus the point $[1:0]$ is accounted for, including any multiplicity at that point. Homogeneous forms of the same degree with the same geometric zeros and multiplicities agree up to scalar over the splitting field, hence over $k$ by looking at a nonzero coefficient. When all the quotients are constant the configuration is empty. Equality of the normal ranks and of both sets of singular indices is still required.

To verify that the index computation is effective, let $u_j$ denote the kernel dimension for right polynomial vectors of homogeneous degree $j$. The canonical block with $\nu$ rows and $\nu+1$ columns has equations $xv_i+yv_{i+1}=0$. Since $x,y$ are coprime, the solution module consists of multiples of
\[
 (y^\nu,-xy^{\nu-1},\ldots,(-x)^\nu)^\top.
\]
This includes the index-zero block. The transposed blocks and the regular part have zero right kernel over the fraction field. Hence $u_j-u_{j-1}$ counts exactly the indices at most $j$, with $u_{-1}=0$. Both the kernel dimensions and these index counts are unchanged by extending scalars. Strict equivalence is considered first over $k$ using the classification there. Extending scalars in the projectivity test introduces no new equivalences into our answer because the only accepted substitutions are defined over $k$.

One special case of the projectivity step illustrates why counting geometric roots alone would be inadequate. For two conjugate points in a quadratic extension, their common field of definition is preserved by any $k$-projectivity. If the two configurations have the same field, the affine expression for $\beta$ in terms of $\alpha$ sends the remaining root to its conjugate automatically. The multiplicity colors of a conjugate pair must be identical. The corresponding rational case has no such color constraint, and the bijection must actually match colors.

\section[Quadratic algebras]{A determinant test from multiplication}\label{mult}
For this section let $k$ be any field. Write $T[g_1,g_2,g_3]$ for substitution into its arguments, so $(T[g])[h]=T[gh]$ with componentwise multiplication. The determinant convention depends on this choice.

Let $K$ be a two-dimensional commutative associative unital $k$-algebra with a fixed basis. Write $M_a$ for multiplication by $a\in K$ and $N(a)=\det M_a$. Consider
\[
T_K(x,y,z)=z^\top(xy)
\]
where the product is a coordinate column. This tensor is concise, since multiplication by the unit is the identity and products span $K$.

\begin{prop}\label{pr:isotopy}
The stabilizer of $T_K$ under independent invertible substitutions is exactly the set of triples
\[
\big(M_a\sigma,\ M_b\sigma,\ (M_{ab}\sigma)^{-\top}\big),
\qquad a,b\in K^\times,\quad \sigma\in\operatorname{Aut}_k K.
\]
\end{prop}
\begin{proof}
Indeed if $(g,h,l)$ stabilizes the tensor then $g(x)h(y)=f(xy)$ with $f=l^{-\top}$. Substitution of the unit gives $f=M_a h=M_b g$ for $a=g(1),b=h(1)$. Invertibility forces both $a,b$ to be units. Dividing $f$ by $ab$ now gives a unital multiplicative linear bijection $\sigma$, and the formula follows. The same argument between two such tensors yields an algebra isomorphism between their algebras. Conversely an algebra isomorphism gives such a tensor equivalence by taking the inverse transpose in the last slot.

\end{proof}

For a change between algebras in different bases, define $\det\sigma$ using the given bases of the domain and codomain. There is no requirement that it be the determinant of an automorphism of one fixed algebra.

For the stabilizer itself and $e=\det\sigma$, the possible determinant triples are precisely
\[
\left(eN(a),\ eN(b),\ \frac1{eN(a)N(b)}\right).
\]
Their product is $e$. For any triple of nonzero scalars $(D_1,D_2,D_3)$, set $e=D_1D_2D_3$. The triple occurs if and only if $e$ occurs as an automorphism determinant and $D_1/e,D_2/e$ are both norms.

\subsection{A single ordinary orbit}
For $K=k[t]/(t^2-d)$ with $d\ne0$, take the basis $1,t$ and put $U_m=\operatorname{diag}(1,m)$. Let $N_d$ be the subgroup of $k^\times$ consisting of values $a^2-db^2\ne0$. These are the determinants of multiplication by units. For $m\in k^\times$ define
\[
B_m(x,y,z)=T_K(U_m x,U_{1/m} y,z)
=(x_1y_1+d x_2 y_2)z_1+(m x_2y_1+m^{-1}x_1y_2)z_2.
\]
All $B_m$ lie in a single ordinary orbit. A special-linear equivalence between $B_m$ and $B_r$ exists precisely when the stabilizer of $T_K$ realizes $(m/r,r/m,1)$, by composing the indicated substitutions with the equivalence and the inverse target substitutions. This forces $e=1$, and the exact criterion is again
\[
m/r\in N_d.
\]
With $d=-1$ and $r=1$, this gives the test for a sum of two squares used below. For rational $m$ in characteristic zero only two rational entries vary. Multiplying both arrays by $m$ for positive integer $m$ gives an integer pair without changing the answer.

\section[Two-dimensional cubes]{Exactly what the full two-dimensional cube decides}\label{two}

Here $k$ is \textbf{any computable field}, with no factorization hypothesis. Write
\[
K(p,d)=k[t]/(t^2-pt-d),\qquad Q_{p,d}(x,y)=x^2+pxy-dy^2.
\]
The latter is the determinant of multiplication by $x+yt$ in the basis $1,t$.

\begin{thm}[Two-dimensional cubes]\label{th:two} Ordinary $2\times2\times2$ isomorphism is computably many-one equivalent to isomorphism of the algebras $K(p,d)$. In characteristic different from two this is just the square test. Special-linear $2\times2\times2$ isomorphism is computably many-one equivalent to the following single joint test.

\begin{itemize}
\item In characteristic different from two, given $d,m,n\in k$, require that $m,n$ be nonzero and both represented by $Q_{0,d}$.
\item In characteristic two, given $p,d,u,m,n\in k$, require that $m,n$ be nonzero and both represented by $Q_{p,d}$, and that $a^2-pa=u$ have a root in $k$.
\end{itemize}

Representations are independent, with a common quadratic algebra. Thus in odd characteristic or characteristic zero the special-linear problem has exactly the Turing degree of one uniform norm test. Allowing $d=0$ includes the square test. In the ordinary comparison the square test means membership in the set of \textbf{nonzero} squares, with zero a negative input.

\end{thm}
\begin{proof} Compare the three radical dimensions first. Apart from zero and rank-one tensors, the only nonconcise case up to permuting slots is a one-dimensional first quotient with a nonsingular $2\times2$ bilinear form on the remaining slots. The first quotient may be scaled arbitrarily even by ambient determinant-one substitutions, by compensating on its radical. The other two slots have no slack. Consequently ordinary comparison is automatic and special-linear comparison requires exactly that the ratio of the two matrix determinants be a square. This is sufficient since after rescaling the matrices have equal determinant, and their quotient gives a change of determinant one. Rank-one tensors are equivalent even under determinant-one substitutions by the slack argument in all three slots. These special-linear cases fit the joint test with $d=0,n=1$ and, in characteristic two, $p=u=0$. Use the determinant ratio for $m$, or $m=1,0$ for known yes and no answers respectively.

For a concise tensor write $T(x,y,z)=z^\top(x_1M+x_2N)y$. Some slice combination is invertible. Otherwise the two independent slices have rank one and their sum has rank at most one, so their image lines or their kernel lines coincide. Either violates conciseness. Normalize by invertible substitutions to $M=I$ and $N$ nonscalar. There exists $v$ such that $v,Nv$ are independent since a linear map preserving every line is scalar. In this basis $N$ acts as multiplication by $t$ on $k[t]/(\chi_N(t))$ with $\chi_N$ its characteristic polynomial. This identifies the tensor with $T_K$ for an algebra $K=K(p,d)$ by known invertible substitutions.

The multiplication-tensor argument proves the ordinary equivalence, in both directions. Definite yes and no answers can use comparison of the dual numbers with themselves and with the split algebra respectively. When two is invertible, complete the square to set $p=0$ in each algebra. Two nonzero parameters $d,d'$ then give isomorphic algebras exactly when $d/d'$ is a square. Indeed the image of the second generator has form $a+et$ with $e\ne0$, and its square lying in the ground field forces $a=0$. This also separates $d=0$ from nonzero $d'$. Conversely comparing with $d'=1$ tests nonzero square membership.

For the special-linear comparison, write the two inputs as $T_K[A_1,A_2,A_3]$ and $T_{K'}[A'_1,A'_2,A'_3]$ with known substitutions, where $K'=K(p',d')$. Define
\[
D_i=\det A_i/\det A'_i,\qquad e=D_1D_2D_3.
\]
A special-linear equivalence exists exactly when a triple $(g,h,l)$ with these three determinants satisfies $T_K(gx,hy,lz)=T_{K'}(x,y,z)$. This follows by composing with $A_i$ on the left and $(A'_i)^{-1}$ on the right. The multiplication argument shows that the underlying algebra isomorphism $\sigma:K'\to K$ must have determinant $e$. Thus $\sigma(t')=a+et$. Substitution in the defining polynomial gives exactly
\[
2a+pe=p',\qquad a^2-p'a=d'-e^2d.
\]
The remaining conditions are that $m=D_1/e$ and $n=D_2/e$ be represented by $Q_{p,d}$. Indeed for such units the determinant of the inverse transpose in the third slot is then $D_3$, as required. No isomorphism or norm witnesses need be found.

When two is invertible, use the completed-square bases from the start, recording their effects on the $A_i,A'_i$. The isomorphism conditions reduce to $a=0$ and $d'=e^2d$. In characteristic two, check $p'=ep$ and divide the remaining equation by $e^2$. This gives the required root test with $u=d'/e^2-d$ and unknown $a/e$. A failed scalar equality gives a fixed negative instance of the joint test.

Conversely for nonzero $m,n$ take $K=K(p,d)$ and use substitutions of determinants $(m,n,1/(mn))$ on $T_K$, for example the diagonal matrices $U_s$ above with these three values of $s$. Compare against $T_{K'}$ without substitutions. When two is invertible use $p=0$ and $K'=K$. In characteristic two use $K'=K(p,d+u)$. Then $e=1$, so the required conditions are exactly the given joint test. If either prescribed norm is zero, return a fixed inequivalent pair such as zero and a rank-one tensor. This completes the reductions.
\end{proof}

\subsection{The role of the product of the determinants}
In the notation of the proof, the isomorphism $\sigma$ is determined by its value on $t'$. Its coordinate matrix has triangular shape with diagonal entries $1,e$. Its multiplication tensor comparison has determinants
\[
 D_1=eN(a_1),\quad D_2=eN(a_2),\quad
 D_3=(eN(a_1)N(a_2))^{-1}
\]
where $a_1,a_2$ are the first two unit multipliers. Thus $D_1D_2D_3=e$ even for a comparison between different algebras. Replacing the determinant of the output map by that of its inverse would in general destroy this equality.

For example, take a nonsplit quadratic field in characteristic zero. Its two automorphisms have determinants $+1,-1$. The condition on $e$ remembers which automorphism can be used before the two norm conditions are tested. For dual numbers, every nonzero scalar occurs as the determinant of an automorphism and the norm is a square. In the split case the norm map is surjective and the automorphisms still have determinants $+1,-1$. All three cases occur among concise tensors. In characteristic two one can have a purely inseparable quadratic field. Here forcing the coefficient of $t$ in the image of $t'$ leaves a square test on the constant term. This explains the separate root test in Theorem~\ref{th:two}.

If $k$ has characteristic different from two and effective factorization, the joint norm problem reduces to two conic decisions. When $d=0$ use factorization to test the two square conditions. For $dm\ne0$ the projective conic
\[
 X^2-dY^2=mZ^2
\]
is nonsingular. A point at infinity forces $d$ to be a square. In that case the form splits into independent linear factors and represents every unit. Conversely any nonsingular plane conic over $k$ can be diagonalized and rescaled to this shape, with all diagonal coefficients nonzero. One can therefore reduce a single conic question to $S_2(k)$ by taking $n=1$ in the joint test. The simultaneous many-one upper bound for \emph{two} conics over our fields will use a special arithmetic feature of those fields.

\section{A symmetric ternary cubic}\label{cubic}

Work first over any characteristic-zero field $k$. Fix $d\in k^\times$, put $H=\operatorname{diag}(1,-d)$ and let $N_d$ be the subgroup of $k^\times$ represented by $x^2-dy^2$. This is the image of the norm on units of $k[t]/(t^2-d)$, including the split case.

For $m\in k^\times$ let $\Phi_m$ be the symmetric tensor with entries
\[
(\Phi_m)_{113}=1,\qquad (\Phi_m)_{223}=-d,\qquad (\Phi_m)_{333}=-3m^3
\]
and their permutations, all other entries zero. Its cubic on the diagonal is
\[
f_m(u,z)=3z(u^\top H u-m^3z^2),\qquad u=(x,y)^\top.
\]
\begin{prop}\label{pr:cubic} For $m,r\ne0$ the following are equivalent.

\begin{enumerate}
\item $\Phi_m$ and $\Phi_r$ are equivalent under three independent invertible changes.
\item $m/r\in N_d$.
\item A single matrix in $\mathrm{SL}_3(k)$ applied in all three slots takes $\Phi_m$ to $\Phi_r$.
\end{enumerate}

\end{prop}
\begin{proof} The slices of $\Phi_m$ are $E_{13}+E_{31}$, $-d(E_{23}+E_{32})$ and $\operatorname{diag}(1,-d,-3m^3)$. They are independent, so the tensor is concise by symmetry. If a matrix $P$ satisfies
\[
\Phi_m(Pv,w,t)=\Phi_m(v,Pw,t)
\]
for every $v,w,t$, each slice times $P$ is symmetric. The first two slices give $P_{31}=P_{32}=P_{12}=P_{21}=0$ and all diagonal entries equal. The third then gives $P_{13}=P_{23}=0$. Thus $P$ is scalar.

Suppose $\Phi_m(Bv,Cw,Dt)=\Phi_r(v,w,t)$. Interchanging $v,w$ on the right and using symmetry on the left gives the preceding identity for $P=BC^{-1}$. Explicitly, with $v=Cx$, $w=Cy$ and $t=Dz$, the two sides of the identity are respectively $\Phi_m(Bx,Cy,Dz)$ and $\Phi_m(By,Cx,Dz)$. Exchanging the other arguments shows that $B,C,D$ are proportional. Hence the two cubics agree under one invertible substitution up to a nonzero overall scalar.

The rank-three quadratic factor cannot split into two linear factors, even over an algebraic closure. The substitution must therefore preserve the unique linear factor up to scalar. It has the form $(u,z)\mapsto (Lu+vz,cz)$, where $L$ is invertible and $c\ne0$. Comparing mixed terms in the quadratics gives $L^\top H v=0$, so $v=0$. Comparing the remaining terms gives
\[
L^\top H L=(m/r)^3 c^2 H.
\]
Evaluation at the first coordinate vector shows that $(m/r)^3c^2$ is a norm. Every nonzero square is a norm, so $m/r$ is a norm.

Conversely put $h=m/r=a^2-db^2$. Multiplication by $a+bt$ has matrix
\[
L=\begin{pmatrix}a&db\\b&a\end{pmatrix},
\qquad L^\top H L=hH,\qquad \det L=h.
\]
Now $\operatorname{diag}(L,h^{-1})$ has determinant one and $f_m(Lu,h^{-1}z)=f_r(u,z)$. Polarization in characteristic zero gives equality of the trilinear forms after that same substitution. This proves the claim.
\end{proof}

Take $d=-1$ and $r=1$ over any ordered field. The power $m^3$ in the single varying entry allows the exact determinant-one substitution with no extraction of roots. Over $k(i)$ the norm form splits and represents every nonzero element.

\subsection{Relation to the conic-determinant family}
For $a,b\ne0$, put $D=\operatorname{diag}(a,b)$. In the notation of \cite[Theorem~6.1]{RationalTI} the linear matrix
\[
 M_{a,b}(u,z)=\begin{pmatrix}z&-u^\top D\\-u&zI_2\end{pmatrix}
\]
is compared with $M_{1,ab}$ to test whether $ax^2+by^2=z^2$ has a nontrivial solution. In our characteristic-zero setting, list the $z$ coordinate first in the row and column slots of $\Phi_m$. The matrix in the remaining slot becomes
\[
 C_m(u,z)=\begin{pmatrix}-3m^3z&u^\top H\\ Hu&zH\end{pmatrix}.
\]
Writing $t=-1/(3m^3)$ gives the exact identity
\[
 \operatorname{diag}(t,-H^{-1})\,C_m(u,z)\,
 \operatorname{diag}(1,-I_2)= M_{t,-dt}(u,z).
\]
Thus the underlying ordinary family already occurs in the conic construction. The displayed transformations depend on $m$, act differently in the two slots, and need not have determinant one. For the constraints used here we compare $\Phi_m$ directly with $\Phi_r$, including $r=1$. The proof of Proposition~\ref{pr:cubic} gives the same substitution in all three slots. Moreover, for $d=-1$ and $m,r>0$ over an ordered field, both conics in this comparison are anisotropic. Indeed $t(x^2+y^2)=z^2$ with $t<0$ forces all three variables to vanish. The earlier target $M_{1,ab}$ has a conic point $(1,0,1)$. Our decision tests the relative norm class of two parameters even when neither associated conic has a point.

\subsection{Concise and absolutely indecomposable cubes in every larger dimension}

For each $n\ge3$ put $w\in k^{n-3}$ and replace $f_m$ by the cubic
\[
3z\left(u^\top H u + m w^\top w - m^3 z^2\right).
\]
Again take its symmetric trilinear form. All three criteria of the claim still agree. This gives the same norm criterion for every fixed side $n\ge3$ \textbf{even on symmetric concise cubes that stay indecomposable over the algebraic closure}.

To check this, put $H_m=H\oplus mI_{n-3}$. The first $n-1$ slices are nonzero multiples of $E_{in}+E_{ni}$ and the last is $\operatorname{diag}(H_m,-3m^3)$. The slices are independent. Symmetry of each slice times $P$ forces row $n$ to vanish off the diagonal by taking an index $i<n$ distinct from the column in question. It also forces each row $i<n$ to be supported on columns $i,n$ with diagonal entry $P_{nn}$. The last slice kills the remaining off-diagonal entries. This scalar conclusion holds over any extension. In particular a direct sum into two nonzero tensors is impossible. The three projections onto the first summand would act identically on the form when applied in the respective slots. For projections $P,Q,R$ we would have
\[
T(Px,y,z)=T(x,Qy,z)=T(x,y,Rz).
\]
Interchanging $x,y$ and using symmetry in the last equality shows $T(Qx,y,z)=T(x,y,Rz)$ as well. Conciseness gives $P=Q$, so they are scalar projections, a contradiction.

The same proportionality and linear-factor argument as before now gives $L^\top H_m L=h^3 c^2 H_r$ for $h=m/r$. Removing the square $(hc)^2$ from the multiplier, this shows
\[
H\oplus mI_{n-3}\ \simeq\ hH\oplus mI_{n-3}
\]
by isometry. Cancel the common lines by Witt cancellation \cite{Lam} to get $H\simeq hH$, so $h\in N_d$. For the cancellation, carry one image vector to the matching vector of equal nonzero length by an orthogonal transformation and restrict to the orthogonal complements. For vectors $v,v'$ of equal nonzero length, reflection in $v-v'$ suffices when that difference has nonzero length. Otherwise $v+v'$ has nonzero length and reflection in the sum followed by negation suffices.

Conversely use the original two-dimensional norm matrix $L_0$ of determinant $h$, acting as $\operatorname{diag}(L_0,I_{n-3},h^{-1})$. This has determinant one and gives the claimed exact cubic substitution. For $d=-1$ and positive integer $m$ the resulting tensor entries are integers. Indecomposability here refers to a direct sum on three separate decompositions of the slots. Even allowing those decompositions to differ does not evade the projection argument.

\begin{rem}\label{rem:reflection}
The map changing the sign of the first coordinate and leaving the others fixed has determinant $-1$ and preserves the form under simultaneous substitution. This observation will correct permutation signs in the larger constructions. On a single comparison between summands the matrix $\operatorname{diag}(L_0,I_{n-3},h^{-1})$ already has determinant one.
\end{rem}

\section{Extending to every format}\label{pad}
Assume $k$ is an ordered field with a computable sequence of positive integers $m_e$ such that $m_e\in N_{-1}$ is a c.e.\ complete test. We give the consequences for a fixed format. For all the fields we use, the arithmetic operations of $k$ are computable.

Adding unused coordinates to any slot introduces precisely those coordinates as its radical when the original tensor is concise. Any invertible equivalence descends to an invertible equivalence on the quotients by the three radicals. Every original special-linear equivalence extends by the identity. The ternary family therefore gives both completeness claims whenever $s\ge3$.

For $s=2$, arrange the dimensions as $2,b,c$. Pad $B_m$ and $B_1$ with zeros, keeping the first slot unchanged. In an ambient special-linear equivalence the first induced determinant is still one, though determinants in the other two quotient slots can change. Composing as above gives an automorphism triple of $T_K$ with first determinant $m$. For $d=-1$ and $m>0$, every unit norm is positive and $e$ is $1$ or $-1$. Thus $m=eN(a)$ forces $e=1$. Conversely a norm gives a true special-linear equivalence already on the small cube. This proves the special-linear lower bound regardless of padding in the last two slots.

If $s=1$, the special-linear problem is comparison of rectangular matrices under determinant-one row and column operations. Equal rank is sufficient except for square invertible matrices, where equality of determinants is necessary and sufficient. To see this, consider the rank normal form with leading block $I_r$. If both sides have slack, independent scalings on unused coordinates realize both stabilizer determinants freely. If only one side has slack, a basis change on the full side and the inverse transpose on the other active block preserve the matrix, and a scaling in the slack realizes the remaining determinant. Thus arbitrary invertible comparisons can be corrected in either case. In the square invertible case one determinant-one change suffices for equal determinants.

Finally the pencil algorithm of Proposition~\ref{pr:pencil} applies uniformly for $s\le2$. It compares the minimal indices and homogeneous invariant factors up to a common projective substitution, using effective factorization and descent from finite splitting fields. Thus effective factorization together with this norm test suffices for the two threshold assertions.

\section{The field of generic conic points}\label{field}

Let $A$ be any computably enumerable subset of the natural numbers. Write $p_e$ for the primes congruent to three modulo four in increasing order, starting at index zero. For each enumerated index take a fresh generic point of
\[
C_e\colon\quad X_e^2+Y_e^2=p_e.
\]
Let $F_A$ be the union of the function fields over $\mathbb Q$ of these finite products of conics, with the inclusions from projections. Empty products are allowed. Each conic is geometrically integral, as is every finite product. More explicitly, upon adjoining $i=\sqrt{-1}$, put $z_e=X_e+iY_e$. The field at each finite stage after this extension is the rational function field in the independent $z_e$ over $\mathbb Q(i)$, with conjugation given by
\[
i\mapsto-i,\qquad z_e\mapsto p_e/z_e.
\]
Indeed $X_e-iY_e=p_e/z_e$ recovers both original coordinates. The conjugation fixes the original field, which has index two by this description and is exactly its fixed field. In particular any element algebraic over $\mathbb Q$ is in $\mathbb Q(i)$ after extending scalars and, being fixed, lies in $\mathbb Q$.

\subsection{Effective presentation, order and factorization}
The enumeration of $A$ is allowed to have repetitions. Each new variable has an index and is adjoined only once. All operations below involve finite lists of these indices.

\begin{enumerate}
\item Enumerate rational expressions with a stage of entry for every coordinate used. Test denominators and equality by rational function arithmetic in the $z_e$. Taking first representatives in this effective enumeration gives a computable presentation. All operations are effective.
\item An order can be fixed by choosing the real branches $Y_e=\sqrt{p_e-X_e^2}$ near $X_e=0$. Expand into formal series with real algebraic coefficients. This map is injective since the $X_e$ are independent parameters and the chosen algebraic branches give the generic point of the integral product. Equivalently, in the complexified description the series $z_e=X_e+i\sqrt{p_e-X_e^2}$ have independent variables and invertible linear terms, so substitution is injective. For a nonzero polynomial expression take the sign of the first nonzero coefficient in total degree, breaking ties lexicographically in a fixed variable order. The monomial order respects addition of exponents, so signs multiply and sums of positives are positive. Use quotients for rational expressions. Equality is already decidable, so searching for this coefficient terminates on every nonzero input. The orders agree on inclusions.
\item Factor a monic polynomial first over the rational function field over $\mathbb Q(i)$ at its input stage. This is effective by clearing denominators and ordinary multivariate factorization. For an elementary implementation, clear to Gaussian integer coefficients and substitute distinct successive powers of one variable with exponents $1,B,B^2,\ldots$ for all variables, including the polynomial variable. Choose $B$ greater than every individual degree. This is injective on the possible factors, since individual degrees add in products. All Gaussian integer polynomial divisors of the resulting nonzero univariate polynomial are effectively enumerable in a finite list. Evaluate at more distinct integers than its degree, avoiding zeros, enumerate the finitely many Gaussian divisors of each nonzero value, and interpolate. Decode exponents and test exact divisibility before using a candidate. Gauss's lemma now gives the required factorization. No new factors arise on adjoining more independent variables. Conjugation permutes the monic irreducible factors. Multiply along each orbit and retain the common multiplicity. These products are irreducible over the fixed field because a further factor would select a proper invariant subcollection. This works in the whole union since the larger complexified fields are purely transcendental extensions. The fixed coefficients can be converted back by enumeration and equality.
\end{enumerate}

\section{Rational sums of two squares}

\begin{prop}\label{pr:norm}
For every positive integer $m$,
\[
m\in\{x^2+y^2:x,y\in F_A\}
\quad\Longleftrightarrow\quad
\{e:v_{p_e}(m)\text{ is odd}\}\subseteq A.
\]
\end{prop}
\begin{proof}
For sufficiency use the defining generic points, the classical two-square theorem for primes congruent to one modulo four \cite{Serre}, $2=1^2+1^2$, squares and multiplication of sums of two squares.

For necessity fix an omitted index $e$ and put $p=p_e$. Every conic used in the field has a point over $\mathbb Q_p$. Its right side is a unit, and modulo $p$ the two sets of squares and of that unit minus squares have cardinalities $(p+1)/2$, so they intersect. Some coordinate is nonzero modulo $p$, and Hensel lifting in it gives a point. Projection from this point rationally parametrizes the conic over $\mathbb Q_p$. Thus the field of any finite product embeds in a purely transcendental extension of $\mathbb Q_p$. If $m=x^2+y^2$ there, specialize the parameters away from the finitely many denominators over the infinite field $\mathbb Q_p$. A nonzero sum of two squares in $\mathbb Q_p$ has even valuation, by dividing out the common power of $p$ and using that $-1$ is a nonsquare modulo $p$. This proves necessity.
\end{proof}
For rational $m\ne0$, a negative sign precludes representation by orderedness, and multiplying by a nonzero rational square clears denominators. The criterion therefore extends to $\Q^\times$ by adding positivity and using signed valuations.

Taking $A$ c.e.\ complete and $m_e=p_e$ proves Theorem~\ref{th:main} for the regular field by Section~\ref{pad}. The small examples in parts 1 and 2 of Theorem~\ref{th:small} have the stated behavior by Proposition~\ref{pr:cubic} and Section~\ref{mult}. Over $F_A(i)$ the two independent linear factors of $x^2+y^2$ allow every nonzero right hand side. The formula for the common determinant-one substitution continues to work over this extension.

\begin{rem}
The same norm criterion holds algebraically for a set $A$ given without any effectiveness assumption. Every field element uses a finite list of coordinates. A representation in a larger union would already be present at some finite stage. This observation is important for the simultaneous assertion below.
\end{rem}

\section[Conics and two-cubes]{The degree of special-linear comparison on two-cubes}\label{conic}

For the fields $F_A$ one can classify all inputs in format $2\times2\times2$. Write
\[
\mathcal F(A)=\{(1,S): S\text{ finite and }S\subseteq A\},
\]
with inputs $(b,S)$ for $b\in\{0,1\}$. The extra bit supplies a uniform negative instance even if $A$ contains every index.

\begin{thm}\label{th:conic} The following problems have exactly the same computable many-one degree.

\begin{enumerate}
\item Membership in $\mathcal F(A)$.
\item Existence of an $F_A$-point on a nonsingular projective plane conic over $F_A$.
\item Special-linear isomorphism of arbitrary $2\times2\times2$ tensors over $F_A$.
\end{enumerate}

In particular the last problem realizes every computably enumerable Turing degree, while ordinary comparison on the same cube stays decidable. Moreover every special-linear instance on the cube can be computably reduced to the single-entry integer family of symmetric ternary tensors above, under ordinary isomorphism.

\textbf{Simultaneous version.} Suppose the input coefficients use only a fixed finite list $J$ of conic coordinates. From these data alone one can compute a bit $b$ and a finite set $S$ such that, simultaneously for every $B\supseteq J$, the conic or special-linear cube instance is positive over $F_B$ exactly when
\[
b=1\quad\text{and}\quad S\subseteq B.
\]
Here $B$ need not be enumerable for the algebraic assertion. Every such condition is realized by an integer conic, by a pair of rational two-cubes under special-linear comparison and by a pair of integer ternary cubes under ordinary comparison. Thus a single conversion works throughout this family of fields.

\end{thm}
\begin{proof} The lower reductions from the finite-set test use $m=\prod_{e\in S}p_e$, the conic $x^2+y^2=mz^2$ and the pair $B_m,B_1$ with $d=-1$. The ternary family $\Phi_m,\Phi_1$ with $d=-1$ also realizes the finite-set test. For bit zero use $m=-1$ throughout, which gives negative instances by orderedness.

In the other direction, the joint test for the cube reduces to two conic decisions, except when $d=0$ where effective factorization suffices. The square test in this case is unchanged by adjoining any additional conic coordinates. Indeed $F_J(i)$ is relatively algebraically closed in the purely transcendental extension $F_B(i)$, and intersection with the fixed field of conjugation gives $F_J$. The changes of bases in the joint test use only the input stage. For $dm\ne0$ the conic $x^2-dy^2=mz^2$ is nonsingular. A point at infinity implies that $d$ is a square, in which case every nonzero $m$ is represented. Two finite-set tests combine by taking the conjunction of the bits and the union of the sets. It remains to reduce \textbf{one arbitrary conic} to one finite-set test.

\subsection*{Step 1. Pass to a rational function field}

Put $L=F_A(i)$. Recall the concrete realization from the field construction,
\[
L=\mathbb Q(i)(z_j:j\in A),\qquad
\sigma(i)=-i,\quad \sigma(z_j)=p_j/z_j,\qquad
F_A=L^\sigma.
\]
Only finitely many variables, with known indices $J\subseteq A$, occur in the input coefficients. Write $L_J=\mathbb Q(i)(z_j:j\in J)$. A conic $C$ with a point over $L$ already has a point over $L_J$ by specializing any additional variables away from the denominators and a nonzero coordinate. This uses only that $L_J$ is infinite.

Solubility over $L_J$ is decidable. We give details of the rational function step following van Hoeij and Cremona \cite{HC}. Diagonalize and induct on the number of variables. At the base $\mathbb Q(i)$ use the Hasse--Minkowski theorem \cite[Theorem~14.6.9]{Voight}. Search for a rational point while searching for a Gaussian prime and a positive power modulo which there is no primitive solution of an integral model. Here primitive means that at least one coordinate is a unit at that prime. A finite local obstruction is detected this way by compactness, and the complex place is automatic. The local-global theorem guarantees termination.

For the inductive step over $E(t)$, with $E$ the field in the remaining variables, write the equation as $aX^2+bY^2+cZ^2=0$ for pairwise coprime squarefree $a,b,c\in E[t]$. Clear denominators, remove square factors by scaling coordinates, and remove common factors. A prime dividing two coefficients can be moved to the third by multiplying the equation by that prime and removing squares.

For each prime $P$ dividing $a$, require $-c/b$ to be a square modulo $P$, and impose analogous tests cyclically. This is necessary by taking a primitive polynomial solution. If $Y,Z$ both vanished modulo $P$, squarefreeness would force $X$ to vanish too. These tests are effective. For $w\ne0$ in $E[t]/P$, the algebra obtained by adjoining a formal square root of $w$ is a field exactly when $w$ is a nonsquare. This finite separable $E$-algebra has a single generator, since one can choose an element separating all embeddings over an algebraic closure by avoiding finitely many proper linear subspaces over the infinite field $E$. Find one by enumeration and the power-basis test. Factorization over $E$ decides irreducibility of its minimal polynomial, using ordinary multivariate factorization after clearing denominators.

Write $A_1,A_2,A_3$ for the three degrees and $D$ for their sum. The chosen residue roots give linear congruences such as $Y\equiv \sqrt{-c/b}\,Z\bmod P$, imposing at most $D$ scalar conditions and ensuring divisibility of the left side by $abc$.

\begin{itemize}
\item If the degrees do not all have the same parity, take coordinate polynomials of degrees strictly less than $(D-A_i)/2$. There are $D+1$ coefficients in total, since two of the bounds are half-integral. A nonzero solution of the linear conditions gives a left side of degree below $D$, hence zero.
\item Otherwise test the conic of the three leading coefficients over $E$ recursively. This is necessary by looking at the highest degree in a polynomial solution, with zero entries for the terms below that degree. If soluble, take coordinate degrees at most $(D-A_i)/2$, giving $D+3$ coefficients. Require the three coefficients at these upper bounds to lie on the line spanned by one solution of the leading conic. These two more linear conditions still leave a nonzero solution, now with the degree-$D$ coefficient zero. Again divisibility implies the equation.
\end{itemize}

This proves the required decision step. A negative result gives the bit-zero answer. Otherwise find a point over $L_J$ by enumeration.

\subsection*{Step 2. Reduce descent to one norm}

Parametrize $C$ from the point by lines, obtaining an isomorphism $\mathbb P^1\to C$ over $L_J$. Transferring conjugation to $\mathbb P^1$ gives $[v]\mapsto[M\sigma(v)]$ for some $M\in\mathrm{GL}_2(L_J)$. Indeed, composing the transferred map with coordinate conjugation gives an automorphism of the projective line, hence a fractional linear map. The matrix can be recovered from the images of three distinct points. Since conjugation squares to the identity,
\[
M\sigma(M)=b I,\qquad b\in L_J^\times.
\]
Conjugating this equality and comparing with $\sigma(M)M=bI$ gives $\sigma(b)=b$.

An $F_A$-point is equivalent to a fixed projective point over $L$, since dividing homogeneous coordinates by a nonzero coordinate makes any fixed point rational over the fixed field. A fixed line gives $M\sigma(v)=h v$ for some $h\in L^\times$, whence $b=h\sigma(h)$. Conversely if $b=h\sigma(h)$, the map $\tau(v)=h^{-1}M\sigma(v)$ is a semilinear involution. For any nonzero $v$, either $v+\tau(v)$ is a nonzero fixed vector or $iv$ is one. Thus the conic question is exactly membership of $b$ in the image of $h\mapsto h\sigma(h)$.

\subsection*{Step 3. Remove all nonconstant factors}

Use the Laurent polynomial ring $\mathbb Q(i)[z_j^{\pm1}:j\in J]$, a unique factorization domain preserved by $\sigma$. Factor $b$ in its fraction field. Conjugation permutes prime classes modulo units. The signed exponents are equal on exchanged pairs. On each fixed prime the exponent must be even for a norm. This is still necessary after adjoining any extra variables, because prime elements remain prime and distinct classes remain distinct in Laurent polynomial extensions.

If a parity test fails return bit zero. Otherwise choose $h_0$ using half each fixed exponent and the full common exponent on one prime of each exchanged pair. Then $r=b/(h_0\sigma(h_0))$ is a fixed Laurent unit. It lies in $\mathbb Q^\times$ since the exponent vector of a monomial is negated by $\sigma$ and its coefficient is then fixed by ordinary conjugation.

A rational $r$ is a norm precisely if $r>0$ and every $p_j$ with odd valuation in $r$ has $j\in A$. This follows by clearing the denominator with a rational square and applying the arithmetic input above. Equivalently, if $r=h\sigma(h)$ then the exponents of $h$ on each exchanged pair are opposite and the fixed exponents are zero. Dividing $h$ by factors of the form $g/\sigma(g)$ makes it a Laurent unit over a finite larger variable set, so $r$ is the product of a Gaussian rational norm and integral powers of the corresponding $p_j$.

Thus the reduction returns the positivity bit and the finite list of these indices. All calculations before the final test used only $J$. Every argument therefore holds with $A$ replaced by any $B\supseteq J$, proving the simultaneous version. The result on Turing degrees follows since $\mathcal F(A)$ and $A$ compute one another by singleton tests and finite conjunctions.

\end{proof}

\begin{cor}\label{cor:uniform}
Given a conic or a pair of two-cubes as above using indices $J$, there is an algorithm that either rules out solubility over all $F_B$ with $B\supseteq J$, or computes the unique least such $B$ with solubility, as a finite set. It can also find a witness over the least field in the latter case.
\end{cor}
\begin{proof}
The zero bit in the simultaneous test gives the first case. Otherwise $J\cup S$ is the least set. Enumerate points or changes of basis over this finite-stage field and test them until a witness has been found. Termination follows from the membership criterion. For a conic we work in the three usual affine charts.
\end{proof}

The simultaneous formulation clarifies why enumeration of a positive instance gives less information than the reduction. A witness may use coordinates of many conics unrelated to the final rational norm condition. The criterion decides exactly which extra indices must occur in \emph{any} field of definition of a witness among this family of extensions.

\section[Binary inputs]{Binary tensors with one changed bit}\label{binary}
The one-entry symmetric family uses unbounded integers. We next remove them while keeping the minimum side three. Use any ordered field $F$ as in Section~\ref{pad} and assume the integers used in the norm test are greater than one.

\subsection{Detecting similarity of ternary forms}

For a nonsingular symmetric three-by-three matrix $Q$, let the tensor $T(Q)$ have as its four slices the three standard skew matrices $E_{ij}-E_{ji}$ for $i<j$ and the matrix $Q$. Two lists of independent slices are tensor isomorphic exactly when their spans are equivalent by left and right invertible maps. The remaining factor implements any change of slice basis.

\begin{lem}\label{lem:skew}
Two spans $S(Q)=\operatorname{Alt}_3+F Q$ and $S(Q')$ are equivalent by invertible row and column operations exactly when $Q,Q'$ agree up to congruence and a nonzero scalar. \end{lem}
\begin{proof}
In fact with
\[
K(v)=\begin{pmatrix}
0&-v_3&v_2\\
v_3&0&-v_1\\
-v_2&v_1&0
\end{pmatrix}
\]
direct expansion gives
\[
\det(K(v)+sQ)=s\big(v^\top Qv+s^2\det Q\big).
\]
The quadratic factor has rank four, so cannot be a product of linear forms even geometrically. The unique linear factor thus recovers the alternating hyperplane under any equivalence. Suppose $M\mapsto P M R^\top$ preserves that hyperplane. For each nonzero $v$ the two kernel lines of $K(v)$ are both spanned by $v$. Its transformed kernel lines are spanned by $P^{-\top}v$ and $R^{-\top}v$ and must agree. A linear transformation fixing every line is scalar, so $R$ is proportional to $P$. Taking symmetric parts now proves the claim. The converse follows by congruence.
\end{proof}

Set $Q_m=\operatorname{diag}(1,1,-m)$. This form is isotropic exactly when $m$ is a sum of two squares since the field is ordered. Every nonsingular isotropic ternary form is similar to $Q_1$. Indeed one can complete an isotropic vector to a hyperbolic pair, split off its plane and normalize the remaining line by overall rescaling, which preserves the hyperbolic plane up to isometry. Therefore
\[
T(Q_m)\cong T(Q_1)
\quad\Longleftrightarrow\quad
m\in N_{-1}.
\]
Over $F(i)$ the vector $(1,i,0)$ always gives isotropy.

\subsection{Trading coefficients for positions}

Here is a choice of coordinates that keeps the total number of changed bits at one. In this argument $m>1$. Replace the ternary form by
\[
R_m=\begin{pmatrix}1&0&1\\0&1&0\\1&0&1-m\end{pmatrix}.
\]
The substitution $x\mapsto x+z$ carries the polynomial $x^2+y^2-mz^2$ to this form. A fourth generator of $S(R_m)$ alongside the three skew matrices is $R_m+E_{13}-E_{31}$. Its rows are $e_1+2e_3$, $e_2$ and $(1-m)e_3$. For the comparison form $R_1$ the last row is zero. This is why changing just one bit will suffice.

Choose a surjection $\pi:W\to F^3$ with the following images of standard basis vectors. Begin with both signs of $e_1,e_2,e_3$. Provide also both signs of $e_1+2e_3$ and $(m-1)e_3$ by a sequence of additions, adjoining both signs of every intermediate result. Use binary doubling and addition, hence $O(1+\log m)$ coordinates in total.

The kernel has a basis of zero-one vectors of weight at most three. Initially use the three opposite-pair sums. For each new sum $a+b$ take the vector with ones in the positive summand positions and the new negative position. Then take the new opposite-pair sum. If an addition uses the same position twice, first adjoin a duplicate with the same image, pairing it by a kernel relation with the old opposite. All relations are independent because each introduces one new position. Their number is the dimension of the kernel.

Use as matrix space the full inverse image of $S(R_m)$ under $1\otimes\pi$ on $F^3\otimes W$. For both inputs use the same $W$ and $\pi$. Include as slices the products of each row basis vector with each kernel basis vector. Lift the three skew generators using the indicated signed basis images, one bit in each of two rows. For the last generator put one bit in each of the first two rows at the indicated images. Put a third bit at the image $-(m-1)e_3$ in row three only on the $m$ side. This gives bases of the two inverse images. If $w=\dim W$, the resulting tensors have format $3\times w\times(3w-5)$. They differ in one entry and every displayed matrix slice has at most three ones.

To verify that the construction uses ordinary TI, note that $S(R_m)$ contains no nonzero rank-one matrix. Nonzero skew matrices have rank two and the symmetric part of any other member has rank three. A rank-one matrix has symmetric part of rank at most two. Hence the subspace of $v\in W$ for which $F^3\otimes v$ lies in the inverse image is exactly $\ker\pi$. It is recovered intrinsically, so every equivalence descends. Conversely every right change of basis on the quotient lifts by choosing a complement of the kernel, and the resulting equivalence carries the full inverse images to one another. The argument also holds over $F(i)$. Taking $m=m_e$ proves the binary claim in Theorem~\ref{th:small}.

\begin{rem}
The quotient is essential. Merely replacing a matrix entry by the sum of many entries in a larger matrix creates new allowed changes of basis. Here all kernel directions have their entire product with the three-dimensional space in the matrix span. No nonzero direction in the quotient has this property. The change in size depends on the bit length of $m$ even if the eventual enumeration of admissible primes is extremely slow.
\end{rem}

\section[Encoding systems]{Encoding systems of tensors over arbitrary fields}\label{markers}

The two threshold theorems distinguish the actions in the same fixed format. We next ask what happens if one can change the format when translating a comparison. We record a construction that works simultaneously over all extension fields, including finite fields of small characteristic. Only its existence and computability are essential below.

\subsection{The data to encode}
A finite system consists of named based vector spaces $V_a$ and a list of tensors of order at most three on them. Occurrences can use the dual of a named space. A comparison uses one invertible map $g_a$ per name, with action $g_a^{-\top}$ on the dual. It has to respect each tensor with its designation in the list. An equivalent description uses scalar multilinear forms on the argument spaces, with the dual used as argument for a contravariant tensor index. For instance, for a bilinear map $V_a\times V_b\to V_c$ use its evaluation on one more argument in $V_c^*$. Then the scalar identity on all three arguments says precisely that the output map intertwines the two bilinear maps.

\begin{prop}[Encoding]\label{pr:marker}
A pair of such systems with the same names and dimensions has a computable translation to one pair of ordinary three-tensors, preserving existence of comparisons over every extension. The output format depends only on the named dimensions and the pattern of constraints. The cost is polynomial in the explicit dimensions and list length. For dense data the entries can be chosen from the input entries and the constants zero and one.
\end{prop}

We give details to account for possible mixing of auxiliary summands. The general reduction from tensor systems is classical \cite{FGS,GQ}. We use rank separation on quotients and two auxiliary copies per occurrence.

\subsection{Placing the variables}
Discard zero-dimensional names and vacuous constraints. Introduce a scalar name $k$ and include its multiplication, so its allowed map is a scalar $u$ satisfying $u^2=u$, hence $u=1$. Pad lower orders to three using this line. In particular one can represent a constant by a trilinear form on scalar arguments. For the multiplication constraint use the two inputs and one dual argument.

Give each argument occurrence its own space, called a center, in the corresponding one of three ordered slots. A center carries a name and a sign according as the argument is a named space or its dual. Use $T_0$ for the sum of the trilinear forms on the distinct triples of centers. The intent is to enforce precisely the allowed substitutions on this separated list. Include, for each name, at least one center of each sign in every slot, adding unused ones when necessary.

For each pair of centers of the same name and opposite signs in different slots add their evaluation pairing to a list of bilinear forms. For a fixed name, these pairs form a connected graph. On one of each sign in each slot they form a cycle of length six, and each additional center has a neighbor in that cycle. Thus preserving each such pairing under separate changes on the centers is equivalent to using one map for all positive copies and its inverse transpose for the negative copies.

For every center $X_p$ add two copies of its dual as leaves in the next slot in cyclic order, both paired with $X_p$ by evaluation. Include these evaluations separately in the list. For each bilinear form $B_e$ in the list create a distinct scalar coordinate $z_e$ in the remaining slot. Call these scalar coordinates markers. Pad with zero pairings so there are exactly $k_0\ge 2$ markers in each slot.

Write $d$ for the total dimension of the centers and leaves. Choose
\[
 L=10(d+3k_0+1),\qquad H=100k_0L,\qquad h_j=H+jL .
\]
For each marker $e$ at position $j$ in its slot, provide two fresh spaces of dimension $h_j$, one in each of the other slots, with a standard dot product $P_e$ between them. These spaces participate only in $P_e$. Form the tensor
\begin{equation}\label{eq:marker}
 T_0+\sum_e z_e(B_e+P_e)+
 \prod_{i=1}^3\left(\sum_{e\text{ in slot }i}z_e\right).
\end{equation}
It is trilinear with distinct coordinate blocks for the indicated coefficients. A system comparison lifts by using its prescribed center maps, the dual maps on the leaves and identities on all other spaces. It remains to prove the converse. We denote target quantities by primes.

\subsection{Recovering the marker quotients}
In each slot let $E_i$ be the subspace obtained by setting all markers there to zero. A contraction at a vector of $E_i$ has rank at most $d+2k_0$. Indeed the center contribution has rank at most $d$ and each remaining entry lies in a marker row or column. If a marker is nonzero, the restriction to the two fresh spaces for that marker has rank at least $H$. Thus each $E_i$ is preserved under every comparison.

On the quotient of the slot by $E_i$, specify a marker vector. Consider the minimum, over lifts of this vector, of the rank of contraction restricted to $E_j\times E_l$ in the other slots. This minimum exists even over an infinite field, since the ranks are bounded integers. It is invariant under comparison. If the support consists of a single position $j_0$ then the minimum lies in $[h_{j_0},h_{j_0}+d]$. Indeed the corresponding fresh block is nonsingular, and the remaining terms on this restriction involve only centers and leaves. A support of size at least two gives rank at least $2H$, by the direct sum of the active blocks. The singleton intervals are pairwise disjoint and below $2H$. The induced map on each marker quotient is therefore diagonal.

Take direct sums over slots when writing the three maps together. They have the form
\[
 (z,u)\longmapsto(Dz,Au+Jz),\qquad u\in E=\bigoplus_i E_i,
 \qquad D=\operatorname{diag}(\delta_e)
\]
with $A,D$ invertible. Treat the three-slot identity as a formal polynomial identity in the coordinates of the three arguments. This is valid because the tensor identity can be checked on basis vectors.

\subsection{Recovering the center maps}
At zero markers we have $T'_0(Au)=T_0(u)$, with one argument from each slot understood. Let $E_0$ denote the direct sum of the three radicals of this restriction. It includes all leaves and fresh spaces and might also include center directions. It is preserved. Write $Q_e$ for the symmetric bilinear form on $E$ obtained from $B_e+P_e$ by putting each pairing into the two opposite off-diagonal positions. Comparing one marker and two $E$ arguments gives
\begin{equation}\label{eq:partial}
 \delta_e Q'_e(Au,Av)=Q_e(u,v)\qquad (u\in E_0,\ v\in E).
\end{equation}
The possible term from the substitution $Jz$ in $T'_0$ vanishes by the radical condition. This calculation uses no division by two.

For the marker $e$ of a leaf belonging to $X_p$, define
\[
 L_e=E_0\cap\bigcap_{f\ne e}\operatorname{rad} Q_f,\qquad
 I_e=Q_e(L_e,-)\ \subseteq E^*.
\]
Equation~\eqref{eq:partial} preserves these constructions, with the dual identification for $I_e$. Every center component of $L_e$ is zero, since each center has a remaining leaf pairing. Every other leaf component is zero as well. Among the fresh spaces only those for $e$ remain. Conversely the indicated leaf and the two fresh spaces belong to $L_e$. Thus $I_e$ is the sum of the coordinate copy of $X_p^*$ and the two fresh dual spaces for $e$. Intersecting the $I_e$ for the two leaves of $X_p$ recovers exactly $X_p^*$. Consequently the center component of $Au$ at $p$ is $G_p u_p$ for an invertible $G_p$, with no dependence on the other components.

The joint kernel $E_*$ of the center projections consists of leaves and fresh spaces. By \eqref{eq:partial} the common radical of the restrictions of the $Q_e$ to $E_*$ is preserved. It is exactly the leaf space $Y$, since the dot products on the fresh spaces are nondegenerate.

\subsection{Removing the marker shifts}
Compare terms of degree two in $z$ and degree one in $u$. The source has no such term. Choose $Au$ supported on a single leaf. Then the only contribution on the target is the evaluation of that leaf on $(Jz)_p$, times $\delta_e z_e$. Since the identity holds for every leaf value and multiplication by $z_e$ is injective in the polynomial ring, each center component of $Jz$ vanishes. Choosing $Au$ next in one fresh space gives the identical conclusion for the paired fresh space. Both choices use that $A$ is invertible. Hence $Jz$ takes values in the leaf space.

At $u=0$ only the product of the marker sums in \eqref{eq:marker} remains. Comparing the coefficients of $z_e z_f z_g$ gives $\delta_e\delta_f\delta_g=1$ for every triple from the three slots. The $\delta_e$ must therefore be constant in each slot, with the three constants multiplying to one. Divide each entire slot map by its own constant. Trilinearity gives another comparison for which every marker multiplier is one.

The resulting equality \eqref{eq:partial} now holds for all $u,v\in E$ because the shift has no center component. For the marker of a center-to-center pairing, evaluate this equality on a center and any vector of $E_*$. On the source the result is zero. On the target the only possible term is the dot-product pairing on the fresh spaces for this marker. Since $A$ induces an isomorphism on $E_*/Y$, both of these fresh components of the image of each center must vanish. Hence evaluation on the two centers themselves gives preservation of their original pairing. The connected pairing graphs enforce the prescribed maps for each name. The identity on $T_0$ gives all the original constraints by restriction to the separate triples. In particular the scalar name is fixed. This proves the converse in Proposition~\ref{pr:marker}. The number of pairings is at most quadratic in the number of centers and leaves, and each added dimension is polynomial in the explicit sizes. This proves the cost assertion.

\section[Unrestricted comparisons]{Equivalence when the format may change}\label{translate}

Write $G_z(K)$ and $S_z(K)$ for the two answers for a pair $z$ over the ground field after scalar extension to $K$.

\begin{proof}[Proof of Theorem~\ref{th:equiv}]
Two constructions give the translations.

\begin{itemize}
\item From $G$ to $S$, add at least one unused coordinate in each slot. Any ordinary substitution extends to determinant one by its inverse determinant on one extra coordinate. Conversely equivalence descends to the quotients by the three contraction kernels. These quotients are unchanged by padding, and maps between them lift in the original format by choosing bases on the kernels. In particular no conciseness is necessary.
\item From $S$ to $G$, use the exterior-power construction separately on each constrained space $V$ of dimension $n$. Give names to $E_j=\bigwedge^j V$ for $1\le j\le r=\lceil n/3\rceil$ with $E_1=V$. Mark $V\times E_{j-1}\to E_j$ by wedge multiplication for $2\le j\le r$. The image spans at every step, so the action is forced by the action $g$ on $V$. Mark the form
\[
  (u,v,w)\longmapsto \operatorname{vol}(u\wedge v\wedge w)
  \]
  on grades as equal as possible with sum $n$, omitting zero grades and using the standard volume. This nonzero form is multiplied by $\det g$ in every characteristic. Use the original tensor as another constraint. The named spaces and all tensors of order at most three form a single ordinary TI comparison by Proposition~\ref{pr:marker}. That construction works over every field and copies entries and constants. Thus the marker argument applies verbatim beyond finite fields.
\end{itemize}

Both arguments hold after arbitrary extension, even for noncomputable extensions. Either translation has infinitely many distinct output instances with the very same answers over all extensions, effectively available by further padding. For the first translation use the original ordinary pair and increase the padding in each slot. For the second, pad the resulting ordinary comparison.

Enumerate the instance strings on two sides. Alternately take the first unmatched string on the left and match it to a fresh translated output on the right, then the first unmatched string on the right and match it to a fresh translated output on the left. Every string is matched after finitely many steps. Simulating until a given string is matched computes the bijection in either direction. No comparison is decided in this argument. \end{proof}

For a dense input of length $L$ the translation from $S$ to $G$ costs polynomial in $L$ and the largest $\binom{n}{\lceil n/3\rceil}$ over constrained slots. This follows by writing the marked maps in standard basis wedges and using the polynomial size bound for named systems. Even in a field with costly arithmetic, the copying construction on valid inputs only needs fixed representations of the constants. In particular the reductions between decisions are polynomial on fixed formats and the reverse translation is polynomial whenever all constrained dimensions are $O(\log L)$. The back-and-forth bijection has no such time claim.

One can discard a constraint in a slot with a nonzero contraction kernel on the source. Given a comparison, precompose there by any map that fixes the quotient and has the required correction determinant on the kernel. This does not affect any other constraint. Thus in the ordinary efficient field model it suffices that the \textbf{kernel-free} slots have logarithmic dimension. When a preliminary computation is used, its cost must be included.

\begin{rem}[Two quantifiers]\label{rem:order}
The map $b$ is chosen before any extension is specified. To compute it one can use the actual input strings and mark output strings as used, without checking any isomorphism. The construction gives infinitely many possible matches for each string by varying the number of unused coordinates. The inverse procedure can run the very same enumeration. This distinction would matter if an equivalence were proved by comparing two complete c.e.\ sets over a single field. Such an argument alone could send a no instance becoming positive in a quadratic extension to one remaining negative there.
\end{rem}

\begin{cor}
Over any computably presented field $k$, if one unrestricted comparison problem is decidable then both are decidable. If a fixed-format restriction of either problem is undecidable, then some fixed-format restriction of the other is undecidable.
\end{cor}
\begin{proof}
The first claim follows from the bijection. For the second use the underlying format-dependent translation directly. Each of the auxiliary dimensions is fixed before the coefficients are specified. A decision at the resulting format would decide the original restriction.
\end{proof}

At side two, for instance, a determinant condition is encoded by a volume form on a two-dimensional space, using no higher exterior powers. Even this step uses several tensors on the original spaces and the ordinary comparison supplied by the encoding can have a larger format. The sharp difference at side two is therefore compatible with this corollary.

\section[Affine torsors]{The point problem represented by comparison}\label{torsor}
There is a geometric interpretation of Theorem~\ref{th:equiv}. Suppose $H$ is an affine group scheme of finite type over a field $k$. A right torsor $X$ is a scheme with right $H$-action which becomes isomorphic to $H$ with its regular right action over a faithfully flat extension. In our setting $X$ is affine of finite type. Over a field it suffices that the map $X\times H\to X\times X$, $(x,h)\mapsto(x,xh)$, is an isomorphism and that $X$ is geometrically nonempty. In that case an algebraic closure supplies a point and trivializes the torsor. See \cite{Stacks,Milne} for the definitions and finite-dimensional subrepresentations of affine groups.

We use affine coordinate presentations consisting of polynomial generators, relations and maps. The torsor condition is a hypothesis. All claims about points over algebras below concern commutative unital algebras. We keep the group scheme structure through the construction. Passing from the named systems to one ordinary pair is only asserted to preserve existence over fields.

\begin{thm}\label{th:tors} Let $H$ be an affine group scheme of finite type over a field $k$, and $X$ a right $H$-torsor with affine coordinate presentation. From equations for these schemes and their structure maps one can construct a finite pair of named systems of vectors, linear maps and bilinear maps such that the comparisons over each commutative $k$-algebra $R$ are naturally in bijection with $X(R)$. The construction is computable over any computably presented field. One can also allow a geometrically empty instance, giving an always false comparison over fields.

Consequently, over fields, a single ordinary TI instance or a single determinant-one TI instance can test point existence. Conversely arbitrary tensor comparisons are point tests for possibly empty affine transporter torsors. These reductions hold for arbitrary formats. We make the exact bijection of witnesses only at the named-system stage.

\end{thm}
\begin{proof} Write $B=k[H]$, $A=k[X]$, with comultiplication $\Delta:B\to B\otimes B$, counit $\epsilon$ and coaction $\delta:A\to A\otimes B$. Retain the actual defining ideals throughout. Geometric emptiness is the unit-ideal test. Below assume nonemptiness.

Choose a finite-dimensional subspace $V\subset B$ containing one and a set of algebra generators, with $\Delta V\subset V\otimes V$. Require that the coactions of a chosen set of generators of $A$ lie in $A\otimes V$. Here are details of this choice. Start with all the required elements in $B$, using the second coefficients of the finitely many coactions in a basis of their first coefficients. For any one element $b$ write $\Delta b=\sum_i b_i\otimes c_i$ with the $c_i$ linearly independent. Coassociativity shows that the span of the $b_i$ is a right subcomodule, and it contains $b$ by the counit. Sum these finite spaces and use a basis $e_i$ of the sum. If $\Delta e_j=\sum_i e_i\otimes b_{ij}$, then
\[
\Delta b_{ij}=\sum_l b_{il}\otimes b_{lj},
\qquad e_j=\sum_i\epsilon(e_i)b_{ij}.
\]
Take $V$ to be the span of the $b_{ij}$.

Define
\[
U=\{a\in A\mid \delta a\in A\otimes V\}.
\]
It contains one and the chosen generators of $A$. It is defined by a linear kernel and hence commutes with scalar extension. After extending to an algebraic closure and choosing a point $x$ of $X$, the orbit isomorphism $h\mapsto xh$ identifies $A$ with $B$, and $U$ with $V$. Indeed $\Delta b\in B\otimes V$ implies $b\in V$ by the counit and the reverse holds by construction. This proves $\dim U=\dim V$ and $\delta U\subset U\otimes V$ by descent. The identification works for every $R$-point over every $R$, since over a field every $R$ is flat and such a point trivializes the torsor over $R$.

Computing $U$ does not require finding $x$. Enumerate polynomials representing elements of $A$, test the linear condition by normal forms in the two coordinate rings and keep independent solutions up to the known dimension. Equality and linear dependence of finite lists use ordinary Gröbner bases over $k$ \cite{CLO}. This terminates by the dimension argument. All base changes above retain scheme structure, without passing to radical ideals.

For $i\ge1$ let $V^i,U^i$ be the spans of products of $i$ elements, including lower degrees since the spaces contain one. Write $B$ as a quotient of the polynomial algebra on a basis of $V$. Take $d\ge2$ bounding the degrees of a finite set of generators of the relation ideal of this presentation, obtainable by elimination. Use the following named data to compare the $V$ side to the $U$ side.

\begin{itemize}
\item Name the spaces in degrees $1$ through $d$, their consecutive inclusions, and the units in degree one.
\item Mark the multiplications $V\times V^i\to V^{i+1}$ and their counterparts on $U$ for $1\le i<d$.
\item Mark the maps $\Delta|_V$ and $\delta|_U$ by their coefficient operators in a common fixed basis of the last factor $V$. This last factor does not change basis in the comparison.
\end{itemize}

The point $x$ gives the pullback of $h\mapsto xh$. Use its \textbf{inverse} from $B_R$ to $A_R$ on all the named spaces, where the subscript denotes extension to $R$. This gives a comparison by equivariance.

Conversely a comparison on degree one sends every relation of degree at most $d$ to zero, by the unit, inclusion and multiplication constraints. It therefore extends to a unital algebra map $B_R\to A_R$. The coefficient operators make it equivariant on generators, hence on the whole algebra. The associated morphism $X_R\to H_R$ is an isomorphism. Indeed an equivariant map between right torsors becomes left multiplication by a group element after a faithfully flat trivialization and so is invertible by descent. Its inverse sends the identity to an $R$-point of $X$. All higher maps were forced because products span. These operations are inverse and respect base change.

Apply Proposition~\ref{pr:marker} for field-valued comparisons, then pad to obtain the determinant-one version. Conversely for a proposed source and target use the equations for a change of basis, with inverse variables and the required determinant conditions. Right composition by the source stabilizer makes the nonempty transporter a torsor, since two maps differ uniquely by such a change, over every test algebra. Geometric nonemptiness supplies a trivialization after a field extension. This proves the converse. \end{proof}

\textbf{Cost distinction.} Only the relation degrees on the group side are needed. Given the finite spaces through that degree and their displayed maps, the last packing step is polynomial in these explicit data. For a finite group scheme and torsor supplied by full coordinate algebra tables one can simply take $V=B,U=A,d=2$, since the unit and multiplication tables present the algebras by relations of degree at most two. This gives a polynomial construction in those table sizes. General presentations need not supply the spaces cheaply. Even the usual coordinate presentation of $\mathrm{SL}_n$ includes a relation of degree $n$.

\section{Changing the number field}\label{change}
We now turn to the algebraic field in Theorem~\ref{th:degree}. The proof first concerns an ordinary number field and its completions. In these sections all fields have characteristic zero. We use only linear algebraic groups, that is, affine algebraic groups. In characteristic zero all finite type group schemes over a field are smooth \cite{Milne}. For a connected group this implies geometric irreducibility. A geometric torsor is smooth by translation from the group over an algebraic closure.

The proof requires the behavior of a locally soluble torsor upon restriction to a sufficiently large number field. Disjointness is a condition on the step that we take, after the base field has been allowed to grow. It will be guaranteed by an Eisenstein condition. To avoid any implicit Hasse principle we state the arithmetic inputs separately and verify the transfer argument.

A torsor for a linear algebraic group $H$ over a field $K$ is a variety on which $H$ acts simply transitively after extending to an algebraic closure. A torsor has a $K$-point exactly when its class in $H^1(K,H)$ is trivial. See \cite{SerreGC,PR} for the interpretation of the pointed set $H^1$. Choosing a geometric point $x$ gives the cocycle determined by $\gamma x=x c_\gamma$. Replacing $x$ by $xh$ gives $h^{-1}c_\gamma\gamma(h)$ in place of $c_\gamma$. Therefore the neutral class means exactly that a geometric point can be moved to one fixed by Galois.

\begin{lem}\label{lem:change}
For a connected linear algebraic group $H$ the following hold.

\begin{enumerate}
\item Over a nonarchimedean local field, a torsor acquires a point over the unramified extension of degree $n$ whenever $n$ is sufficiently divisible, meaning divisible by a fixed positive integer.
\item Over a number field $K$, assume the torsor has a point at \textbf{every} completion. There exists a finite Galois extension $E/K$ such that the torsor has an $L$-point whenever $L/K$ is finite, linearly disjoint from $E/K$ and $[E:K]$ divides $[L:K]$.
\end{enumerate}

\end{lem}
\begin{proof}
 First divide out the unipotent radical. A class trivial in the reductive quotient comes from a torsor of that radical, which is trivial. Indeed in characteristic zero a connected unipotent group is split and one applies additive Hilbert 90 along a filtration by vector groups. This works after every field extension. It therefore suffices to prove both assertions for reductive $H$.

Use Borovoi and Kaletha \cite{BK}, abbreviated BK. Write $M=\pi_1(H)$ for the algebraic fundamental group, a finitely generated abelian group with finite Galois action. Write $M_\Gamma$ for coinvariants under a group $\Gamma$, i.e. the quotient by all $\gamma m-m$.

For a maximal torus $T$ and the inverse image $T_{\rm sc}$ of its intersection with the derived group in the simply connected cover, $M$ can be computed as the cokernel of the map on cocharacter lattices. These are finite rank free abelian groups with continuous action through a finite group. The module $M$ may have torsion. For instance, even over a splitting field one may have a nontrivial local torsion group. Passing to the splitting field alone need not kill a class.

\smallskip\noindent\emph{Local calculation.}
For the local assertion, BK Theorems 4.2.7 and 5.5.1 and Proposition 4.5.1 identify $H^1$ with the torsion in $M_\Gamma$ for the absolute Galois group $\Gamma$, with restriction given by transfer. Write $I$ for inertia and $\phi$ for a Frobenius lift. Choose $f$ so that $\phi^f$ acts trivially on $M$. The unramified extensions of degrees $f$ and $fh$ both have coinvariants $M_I$. Restriction from degree $f$ to degree $fh$ on this group is multiplication by $h$, since representatives for transfer are the powers $\phi^{fj}$ for $0\le j<h$. Choosing $h$ divisible by the exponent of the finite torsion subgroup proves the first assertion.

\smallskip\noindent\emph{Global calculation.}
For the global assertion take $E/K$ finite Galois with no real places splitting a maximal torus of $H$ and its inverse image torus in the simply connected cover of the derived group. In particular the absolute Galois group of $E$ acts trivially on $M$. Write $G=\operatorname{Gal}(E/K)$. If $D$ is such a splitting field write $V_D$ for its places, $M[V_D]$ for the direct sum of copies of $M$ indexed by these places, and $M[V_D]_0$ for the kernel of the coefficient sum $\varepsilon$. The Galois action is diagonal on coefficients and places.

For a finite Galois group $\Pi$ the transfer on an abelian group of coinvariants is the sum over representatives for the right cosets $\Delta\backslash\Pi$ of a subgroup $\Delta$. Independence of representatives follows in the $\Delta$-coinvariants. Replacing the element by its translate permutes the cosets, so the operation is defined on the $\Pi$-coinvariants as well. We use the following identifications from BK.

\begin{itemize}
\item With $\Pi=\operatorname{Gal}(D/K)$, the kernel of localization at all places in $H^1(K,H)$ identifies, preserving the neutral point, with
  \[
  \ker\big((M[V_D]_0)_\Pi\longrightarrow (M[V_D])_\Pi\big).
  \]
  This is BK \S\S7.1--7.3, in particular Propositions 7.2.1, 7.3.1 and 7.3.2. This kernel is killed by $|\Pi|$. Indeed its representatives in the larger module are sums of differences $\gamma u-u$, so the group norm kills them. The norm acts on the smaller coinvariants as multiplication by $|\Pi|$.
\item Take a common finite Galois field $D/K$ containing $E$ and $L$, and put $\Delta=\operatorname{Gal}(D/L)$. Restriction at this level on the displayed class is transfer from $\Pi$ to $\Delta$. To express the result over $EL/L$ one projects places of $D$ to their restrictions on $EL$, leaving coefficients unchanged. This follows from BK Lemmas 5.6.1 and 4.3.1. The former gives transfer in absolute coinvariants, and the latter identifies the coinvariants at splitting levels by projection of places. The cosets for transfer are the same in the absolute and finite groups since the subgroup fixing $D$ lies in the subgroup fixing $L$. Projection to $D$ commutes with the sum over these representatives.
\end{itemize}

In particular it is the projection of places in BK Lemma 4.3.1 that we use on descent from the larger splitting level. It does not multiply each coefficient by a ramification or residue degree. Those degrees arise in a different map on place modules.

For clarity we compute this transfer. A representative of a locally trivial class is
\[
z=\sum_{\gamma\in\Pi}(\gamma-1)u_\gamma,\qquad
u_\gamma\in M[V_D],\qquad
\sum_\gamma(\gamma-1)\varepsilon(u_\gamma)=0.
\]
Since $\Delta$ maps onto $G$ by disjointness, a set $R$ of representatives for $\Delta\backslash\Pi$ can be chosen to act trivially on $E$. For $r\in R$ write $r\gamma=\delta_{r,\gamma}r'$ with $\delta_{r,\gamma}\in\Delta$ and $r'\in R$. For fixed $\gamma$ the $r'$ permute $R$. Hence
\[
\sum_{r\in R}rz
=\sum_{r,\gamma}(\delta_{r,\gamma}-1)r'u_\gamma .
\]
Project to places of $EL$ and identify $\operatorname{Gal}(EL/L)$ with $G$. Each $\delta_{r,\gamma}$ induces $\bar\gamma=\gamma|_E$. The projection of $r'u_\gamma$ has coefficient sum $\varepsilon(u_\gamma)$ because $r'$ acts trivially on $M$. Fix one place $w$ of $EL$. In the expression after projection we can replace each projected $r'u_\gamma$ by $\varepsilon(u_\gamma)[w]$. Indeed the difference has coefficient sum zero, so applying $\bar\gamma-1$ to that difference gives zero in the \textbf{smaller} coinvariants. Thus the transferred class is represented by
\[
[L:K]\sum_\gamma(\bar\gamma-1)\big(\varepsilon(u_\gamma)[w]\big).
\]
The sum alone has augmentation zero and vanishes in the larger coinvariants. Its class is killed by $|G|=[E:K]$ as above. This proves the second assertion, without a Galois assumption on $L/K$.

\end{proof}

\begin{rem}
The sign of the choice of Frobenius in the local argument makes no difference. After the first step all powers used as transfer representatives act trivially on $M$. In the global argument the condition on the degree alone would not justify choosing representatives in $\operatorname{Gal}(D/E)$. The surjectivity of $\Delta\to G$ is what allows one to remove the action of each representative on coefficients. The same place $w$ can then be used for all the summands before applying the degree bound.
\end{rem}

\section{A tower of totally real fields}\label{tower}
Let $A$ be a c.e.\ subset of $\N$. The fields in this construction differ from those in Section~\ref{field}. We will need repeated tests for the same index whose arithmetic obstructions occur at distinct primes. Thus we assign a prime to each \emph{occurrence} $(e,j)$, where $e$ is an index and $j$ may later be a clause number.

Use standard effective number-field arithmetic, including factorization of polynomials and ideals, composita and exact isolation of real embeddings \cite{Cohen}. For existence of prescribed local approximations and for Chebotarev's theorem we use \cite{Neukirch}. The construction only searches for primes with verifiable properties and never requires an effective estimate on their size.

Construct $K_0=\mathbb Q\subset K_1\subset\cdots$ inside the real algebraic numbers. For each pair $(e,j)$ assign its own odd prime $p_{e,j}\equiv3\bmod4$. Use a fixed computable ordering of the pairs of order type $\omega$. At stage $s$ first assign the next prime, strictly increasing, larger than $s$ and all primes chosen earlier, and split completely in $K_s$. Such primes exist by the Chebotarev theorem applied to the Galois closure and $\mathbb Q(i)$. The closure is totally real and hence disjoint from $\mathbb Q(i)$. One simply searches, using ordinary number-field arithmetic. A prime $p_{e,j}$ will be called marked for $e$.

Set $d_s=(s+2)!$. Choose a monic polynomial over $K_s$ of degree $d_s$ with the following properties.

\begin{itemize}
\item It has distinct real roots under every real embedding.
\item At a place above a fresh rational prime $\rho_s$ it is Eisenstein. Take $\rho_s$ unramified in $K_s$, larger than $s$, two and all primes previously chosen, including the new marked prime.
\item At every place above two, above each rational prime $\le s$ and above every marked prime assigned so far, impose the following local conditions. For two, and for each $p_{e,j}$ with $e$ seen by step $s$ in the given enumeration, it generates an unramified field extension of degree $d_s$. At the remaining prescribed places it splits into distinct linear factors.
\end{itemize}

These are compatible open conditions on the coefficients. Use irreducible reduction in the unramified case and approximate a product of distinct linear factors sufficiently closely in the split case, by Hensel's lemma. The latter does not require distinct residues of all roots. Weak approximation in number fields supplies a polynomial and a search in these open conditions is effective. Adjoin a root, choosing for instance the least root for the distinguished real embedding. This gives $K_{s+1}$. Let $K_A$ be the union. This notation fixes the chosen enumeration as well as the set $A$.

For every fixed number field $B$ the steps $K_{s+1}/K_s$ are eventually disjoint from $BK_s/K_s$, with an effective starting point. In fact once $\rho_s$ avoids the rational ramified primes of $B$, the base change $BK_s/K_s$ is unramified at the Eisenstein place. Its valuation-one constant term stays of valuation one there. The defining polynomial is still Eisenstein, proving disjointness. The starting point is effective because $\rho_s>s$.

\subsection{Persistence of disjointness}
If $B$ contains a fixed earlier field $K_a$ and is Galois over it, then $BK_s/K_s$ is Galois for $s\ge a$. Once the bound on ramification is passed, restriction from $\operatorname{Gal}(BK_{s+1}/K_{s+1})$ to $\operatorname{Gal}(BK_s/K_s)$ is then an isomorphism. Indeed the map is injective since $BK_{s+1}=BK_s K_{s+1}$ and the degrees agree by disjointness. A sufficient numerical bound for $s$ is the larger of $a$ and the largest rational prime dividing the absolute discriminant of $B$. This is computable. When $B$ is supplied simply as a finite extension one can enlarge it to a finite Galois closure.

An element has a unique description by its first containing stage and reduced rational coordinates in the successive power bases. Arithmetic, testing the first stage and real order are computable. To factor a univariate polynomial, take $B$ containing the input stage and a splitting field, obtained by ordinary number-field factorization. Beyond the effective starting point the Galois action on the roots does not shrink further, since the later steps are disjoint as just proved. Factoring at that finite stage therefore suffices, even for factorization over the union.

\subsection{Behavior at a fixed prime}
For later use we isolate the exact alternatives. Fix a rational prime $p$ and go to a stage $s\ge p$. If $p$ is odd and has not been marked, it will never be marked because subsequent assignments use larger primes. Each following step then splits at every place above $p$. The same conclusion holds for a marked prime whose index never enters $A$. If $p$ is two, or marked for an index which eventually enters $A$, all steps from some stage onward are unramified of degree $d_s$ at every place above it.

In particular the second case gives local extensions whose degrees become divisible by every fixed positive integer. In the first case each chosen completion at the stage persists without extension. At a marked but never activated prime the completion is exactly $\Q_p$ throughout the tower from the assignment stage, since the prime was chosen completely split at that stage. We will use the latter fact only to detect the arithmetic of the original rational norm equations.

\section{Effective local obstructions}\label{local}
The next two procedures are included to distinguish an existential finiteness assertion from an algorithm. It is not enough that only finitely many completions obstruct solubility. We must obtain a finite list containing them \emph{before} deciding whether any of the indices enters the enumeration.

We explain how to compute a finite set of rational primes containing all finite local failures for a nonempty geometric torsor $X$ under a connected linear group $H$ over a number field $K$, both given by equations with their action. The finite set may be an overestimate.

Over $K$ the group $H$ is geometrically irreducible and smooth, and $X$ is smooth. We describe a finite certificate for using Lang's theorem \cite{Lang} after reduction.

\begin{enumerate}
\item Find a nonempty open $U$ of $H$ isomorphic to an open of a geometrically irreducible hypersurface. Such a description comes from a separating transcendence basis and primitive element of the function field, shrinking the source and target opens. Use a point in dimension zero. One can enumerate the opens, polynomial equations, rational expressions and denominators and check inverse identities on geometric points. Absolute irreducibility of a polynomial of fixed degree is tested by excluding factorizations with bounded factor degrees. Require that $U$ and every translate of $U$ meet, which follows from geometric irreducibility.
\item Record nonemptiness, the group laws and geometric transitivity of the action. Record also a finite cover of $X$ by smooth charts, on each of which a subsystem of equations with an invertible Jacobian minor cuts out $X$. Use generators of the radical ideal. Such charts exist by smoothness and the Jacobian criterion. One may search by checking the equality of zero sets locally and the indicated minors on the charts.
\item These checks are finite first-order assertions over the algebraic closure. The certificates persist outside an effectively found finite set of primes. For instance perform quantifier elimination for algebraically closed fields with the coefficients as parameters, tracking all nonzero constants used for division and all final tests. Equivalently take a finite proof from the axioms of algebraically closed fields with the number-field relations imposed using a primitive element, universally over its conjugates. Only finitely many characteristic exclusions and coefficient denominators occur.
\end{enumerate}

At a remaining place reduce the varieties, using the reduced structures over the finite residue field. The group is geometrically connected since the translates of $U$ cover it, each is irreducible, and all meet $U$. Lang's theorem gives a residue-field point of $X$, and the smooth charts lift it by Hensel's lemma. For any specified rational prime $p$ we can also decide solubility at all places above it together. Write the equations in a rational basis of $K$ and ask for a solution over $\mathbb Q_p$, since $K\otimes_{\mathbb Q}\mathbb Q_p$ is the product of the completions. This uses the classical decidability of the $p$-adic fields by Ax and Kochen and Ershov \cite{AK,Mac,PRq}, with the axioms for $\mathbb Q_p$ effective in $p$. The real places are handled by real closed field elimination.

\section{Positive formulas for transporters}\label{positive}
\begin{thm}\label{th:upper}
Over $K_A$ there is a computable reduction of the point problem for an affine torsor under a linear algebraic group, allowing a geometrically empty input, to $\Pos(A)$. For a nonempty geometric torsor with $c$ geometric components the formula can be taken to be a disjunction of at most $c$ finite conjunctions. In particular this covers independent and simultaneous tensor comparisons under the ordinary and determinant-one actions.
\end{thm}
\begin{proof}

For tensors over $K_A$ first work at a finite stage containing all entries. Take the affine variety of changes of basis carrying one tensor to the other, using inverse variables or determinant-one equations as appropriate. This is either geometrically empty or a torsor under a linear algebraic group, the target stabilizer. This description works also for a single simultaneous change and for affine transporter torsors generally.

Over the algebraic closure its geometric components are disjoint translates of the identity component of the group. All these data are computable over a finite Galois extension of the stage. For example use absolute primary decomposition, or search for a partition into disjoint closed sets each having a dense absolutely irreducible open as above. Density can be checked by computing the ideal of the closure of the open by elimination. The true partition exists since each component is irreducible, and no other such partition is possible. Test the finite Galois action on the pieces by polynomial identities. This also computes the identity component, which is Galois invariant.

Pass to a stage beyond the effective disjointness threshold for the common field of definition of all components. A component not fixed by the Galois action at this stage cannot become fixed later. Since the pieces are disjoint, it contributes no point over the union. A fixed component descends to the stage, for example by uniqueness of the reduced Gröbner basis of its ideal. It is a torsor under the connected identity component of the stabilizer. Apply the local procedure just proved to each such component.

Enlarge the stage again until its index exceeds every rational prime on the resulting finite lists. Local solubility outside those lists persists after extension. At this final stage test each component as follows.

\begin{itemize}
\item A real failure eliminates it because the tower is totally real.
\item A finite failure at an unmarked odd prime eliminates it because all later extensions split there. No new prime on the list can be marked later, by the increasing lower bound on the marked primes.
\item A finite failure at $p_{e,j}$ imposes the test $e\in A$. A failure at two imposes no test.
\end{itemize}

For a surviving component take the conjunction of its tests. The output is the disjunction over components. The empty conjunction is true and the empty disjunction is false.

Necessity follows from persistence at places where the tower splits. For sufficiency suppose one conjunction is true. At the remaining bad places all future steps, from some point on, are unramified of factorial degree. By the first fact on changing fields, the torsor has points at all places of some later number field. To see the simultaneous assertion, start after all finitely many required activations, with finitely many places over each bad prime. From each such place the later local extension is a single unramified field of arbitrarily divisible degree.

At this new stage $K$ choose $E/K$ as in the second fact for the reductive quotient of the acting group. For every later stage $K'$ the composite $EK'$ still splits the Galois action on $M$ and has no real places. Choose a stage $K'=K_s$ so late that $K_{s+1}/K_s$ is disjoint from $EK_s/K_s$ and $[E:K]$ divides $(s+2)!$. Then $[EK_s:K_s]$ also divides $(s+2)!$. The second fact, now applied over $K_s$, gives a point at $K_{s+1}$. This completes the upper reduction. The proof only uses the existence of $E$ at this last step. Computing the formula requires no search for a cohomological splitting field or bound on the time of any activation.

\end{proof}
\begin{rem}[Smooth models and the local list]
For the chart search in Section~\ref{local}, one may work over a finite coefficient extension when displaying absolute irreducibility of an open. In that case enlarge the exceptional rational list by all coefficient denominators and primes required for reduction of the certificate. The resulting open is needed only over the algebraic closure of each residue field. For the Hensel charts of $X$ use equations over the original number field. Smoothness gives, locally, a subset of defining equations with independent differentials cutting out the variety. Clearing the denominators in the corresponding local ideal identities gives principal opens with the stated property. Finitely many suffice by quasi-compactness. One can also enumerate such charts and verify coverage and the required identities by elimination \cite{CLO,BCR}.

At a good finite place, multiplication and inverse give a geometrically connected algebraic group on the reduced special fiber. They descend to the reduced structure since the residue field is perfect, so the product of the reduced schemes is reduced. It suffices to have transitivity on geometric points of the reduced $X$. Choose $x$ there and write $\operatorname{Fr}(x)=xg$ for the finite-field Frobenius. By Lang's theorem one can solve $h\operatorname{Fr}(h)^{-1}=g$, giving a fixed point $xh$. Hensel lifting on the chart containing that point solves the selected equations, stays in the open by the unit conditions and hence solves the original system. This is the only use of Lang's theorem in the reduction.
\end{rem}

\begin{rem}[No effectivity of the final splitting field]
There are two different field extensions in the proof of Theorem~\ref{th:upper}. The one over which the components are defined is computed and used to stabilize the set of possible components. The field in Lemma~\ref{lem:change} for a surviving component is only used to prove the implication from a true conjunction to a rational point somewhere in the tower. An algorithm that attempted to wait for all possible primes to become active would not be a total reduction.
\end{rem}

\section{Realizing positive formulas}\label{realize}
\begin{lem}\label{lem:marked}

For an integer $m>0$ that is a product of distinct marked primes,
\[
m=x^2+y^2\text{ over }K_A
\quad\Longleftrightarrow\quad
e\in A\text{ for every factor }p_{e,j}\mid m .
\]
\end{lem}
\begin{proof}
At an omitted factor the completion stays $\mathbb Q_{p_{e,j}}$ from the time of assignment, so a nonzero sum of two squares has even valuation. Conversely the affine equation is a torsor under the norm-one torus for $\mathbb Q(i)/\mathbb Q$. It has a point at the real place and at all odd primes not dividing $m$. At such a prime the sets of squares and of $m$ minus squares intersect modulo the prime by cardinality, with a nonsingular solution, and Hensel lifting applies. All possible failures then disappear in the tower by the preceding argument. This also proves the corresponding assertion for ratios of such products by clearing a square denominator and removing square factors.
\end{proof}

In the constructions of Sections~\ref{mult} and \ref{cubic}, take $d=-1$. The proofs of those algebraic tests require only characteristic zero. In particular the symmetric ternary form $\Phi_m$ with entries $113,223$ and their permutations equal to one, entry $333$ equal to $-3m^3$ and the others zero has scalar centroid over every extension. Ordinary comparison of $\Phi_m,\Phi_r$ holds exactly when $m/r$ is a norm. In that case a simultaneous determinant-one map exists. The independent special-linear pair $B_m,B_1$ from that proof tests the same norm within a supplied ordinary orbit of two-cubes.

Put a positive formula in disjunctive normal form. For each clause $j$ let $m_j$ be the product of its marked primes $p_{e,j}$, removing duplicate atoms within a clause. Use the empty product for true. For a nonempty list of clauses compare the two sums
\[
\bigoplus_{|I|\ {\rm even}} \Phi_{\prod_{j\in I}m_j}
\qquad\text{and}\qquad
\bigoplus_{|I|\ {\rm odd}} \Phi_{\prod_{j\in I}m_j}.
\]
If a clause is true, toggling its index matches the summands by isomorphisms. If all are false, two distinct subsets have a differing clause, and its unactivated factor occurs in no other clause. Thus no summand on one side matches any on the other. Ordinary equivalence must match summands since the centroid of the sum is the product of the scalar centroids. Indeed conciseness kills off-diagonal maps by testing one slot in a different summand from the other two. Conjugation must permute the primitive idempotents.

If there are $r\ge 1$ clauses the cube side is $3\cdot 2^{r-1}$. Each successful matching uses determinant-one maps on the individual summands. The same permutation applied to all slots may introduce sign $-1$ into all three determinants. In that case compose with the reflection in Remark~\ref{rem:reflection} on precisely one summand, in all three slots. The resulting simultaneous comparison has determinant one. An empty disjunction gives zero versus a nonzero symmetric cube. This construction uses integer entries throughout.

For clarity, the centroid of a trilinear form $T$ used here consists of triples of endomorphisms $(P_1,P_2,P_3)$ such that
\[
 T(P_1x,y,z)=T(x,P_2 y,z)=T(x,y,P_3 z).
\]
For a symmetric concise form all three endomorphisms coincide. For example interchange the first two arguments in the comparison with the third expression and apply conciseness. For a direct sum of concise forms, take $x$ in one summand and $y,z$ in another. The second expression vanishes, so the component of $P_1x$ in the summand of $y,z$ vanishes by conciseness. Likewise for the other slots. Thus on the displayed sums the algebra consists precisely of simultaneous scalar actions chosen independently on the summands, by Proposition~\ref{pr:cubic} and its proof. Conjugation by a triple in \eqref{eq:comp} preserves this condition in the three separate endomorphism spaces, hence permutes the coordinate projections in the same way in all slots. This justifies the matching assertion even under independent changes and even if several parameters give isomorphic summands.

\begin{cor}\label{cor:lower}
On unrestricted formats over $K_A$, both independent actions and both simultaneous actions on symmetric cubes have degree $\Pos(A)$. For the special-linear two-cube the degree is $\ConjLang(A)$.
\end{cor}
\begin{proof}
The construction just given yields all four lower reductions for the first statement. Theorem~\ref{th:upper} gives the upper reductions, since a stabilizer within each algebraic group is itself a linear algebraic group. For the last assertion, Theorem~\ref{th:two} gives a conjunction of two norm tests with nonzero right hand sides, apart from effectively decided cases. If $d=0$ use effective factorization. Otherwise each equation $x^2-dy^2=m$ is a torsor under the norm-one torus, which becomes $\mathbb G_m$ over an algebraic closure. It is connected, even when the original algebra splits. Hence there is at most one conjunction per test by Theorem~\ref{th:upper}. Concatenate the conjunctions. Conversely a single product of the marked primes, one per atom of a conjunction, is tested by $B_m,B_1$ from Section~\ref{mult}. Constants may be handled separately.
\end{proof}

Take $A$ c.e.\ complete. The assignment of the prime $p_{e,0}$ is computable from $e$ since its stage is known in advance. Whether that prime becomes active is a separate question. Lemma~\ref{lem:marked} proves that $m_e=p_{e,0}$ gives a c.e.\ complete sequence of norm tests. This finishes Theorems~\ref{th:main} and \ref{th:small} for the totally real tower by Sections~\ref{pad} and \ref{binary}.

\section[Format hierarchy]{Strict growth of fixed-format many-one degrees}\label{hier}
The positive formula for a transporter comes with a finite numerical bound on its number of clauses whenever the dimensions are fixed. To make the resulting distinction visible, choose the enumeration of $A$ to separate finite disjunctions of increasing lengths.
Write $\operatorname{DNF}_k(A)$ for the language testing at most $k$ disjuncts, each a finite conjunction of positive membership tests, with constants allowed. On any finite set of formats and any of the four actions our upper reduction has this form for some fixed $k$. Indeed the numbers and degrees of the defining equations and the number of variables of the transporter are bounded. The number of geometric components is bounded by the product of the degree bounds, taken at least one per equation. To see this intersect successively with the hypersurfaces. Retain contained components and use the projective Bézout bound \cite{Fulton} on each other component. For the independent ordinary action on cubes of side $n$, one such bound is
\[
 3^{n^3}(n+1)^3.
\]
Indeed the $n^3$ coefficient equations are of degree at most three in the matrix entries, and for each matrix $g_i$ we use one additional equation $u_i\det(g_i)=1$. The special-linear case uses equations of degree $n$ in place of the latter three. The simultaneous actions can use a single matrix. A polynomial equation that holds identically introduces no new component. We may use the projective bound by taking closures at each step and then restricting back to affine space. This gives the same bound for the number of geometric components of the original affine locus. Thus a single computable bound works for the chosen formats even as field elements vary.

\begin{lem}\label{lem:priority} There exists a computably enumerable $A$ such that for every $k\ge1$ the disjunction of $k+1$ individual membership questions to $A$ does not many-one reduce to $\operatorname{DNF}_k(A)$.

\end{lem}
\begin{proof} List the requirements for all pairs of a positive $k$ and a partial computable map in priority order. Each requirement starts by choosing $k+1$ fresh, distinct numbers outside all previously used numbers and higher restraints. Wait for its map to halt on that tuple. Use the usual staged dovetailing, giving each of the first $s$ requirements a turn by stage $s$. The only numbers ever put into $A$ are the acting requirement's own fresh numbers.

If the map halts, interpret malformed output as false. Freeze the other atoms in its output at their current values, temporarily treating the fresh numbers as Boolean variables. No formula with $k$ such conjunctions can compute their disjunction. If false at the zero vector, each term can be true at at most one unit vector. So at the zero vector or some unit vector the proposed answer differs. Enumerate the fresh number indicated by that unit vector if used, restrain all negative atoms of the proposed output and all unenumerated fresh numbers of the tuple, and mark the requirement satisfied. Cancel all lower requirements, permanently abandoning their old tuples and removing their restraints. Lower requirements later take fresh tuples. A higher action may cancel the present requirement in the same way.

By induction each requirement is cancelled only finitely often. After its last initialization it either witnesses divergence or acts once, and its chosen discrepancy is permanent because lower requirements respect its restraints. No lower action can enumerate a waiting requirement's numbers since fresh tuples are disjoint even from abandoned ones. This proves the lemma.
\end{proof}

Fix that $A$. A disjunction of $k+1$ individual tests uses one fixed cube size in the even and odd construction, independent of the queried indices. Hence some fixed size cannot reduce to the chosen bounded targets. The hard source comparisons can be taken symmetric, with a direct sum of scalar-centroid summands. To see strict growth in both directions of the comparison, an earlier fixed format reduces to some $\operatorname{DNF}_k(A)$ and then to a later fixed format by the same construction. To obtain exactly $k+1$ clauses remove all false clauses first, repeat an existing clause to reach the prescribed length, and use a fixed inequivalent pair of that output size if none remain. Give repeated clauses fresh occurrence labels. The size can be taken larger by increasing $k$. No reduction in the opposite direction exists by the lemma. Choosing $k$ to bound all four conventions at the earlier size proves the simultaneous strict hierarchy.

\subsection{A gap already at six}

For the same choice of $A$ we have the strict many-one inequalities
\[
 G_2(K_A) <_m S_2(K_A)
 <_m G_6(K_A) \le_m S_7(K_A),
 \qquad
 S_2(K_A) <_m S_6(K_A),
\]
where subscripts denote cube sides and the three changes of basis are independent. Indeed ordinary comparison at side two is decidable, whereas its determinant-one variant has degree $\operatorname{And}(A)$ and $A$ cannot be decidable by the lemma. For either reduction from side two to side six reduce a conjunction to a norm test on a single ternary form pair and zero-pad. For strictness compare
\[
 \Phi_1\oplus \Phi_{m_1m_2}
 \qquad\text{with}\qquad
 \Phi_{m_1}\oplus \Phi_{m_2}
\]
using the ternary forms $\Phi_m$ of the norm construction, with $m_i$ the distinct marked primes for the two tests. This is exactly the two-clause disjunction by the even and odd argument. A successful matching uses simultaneous determinant-one maps on summands. If swapping the blocks changes the total determinant to $-1$, reflect the first coordinate of one summand simultaneously in all slots. This preserves the form and corrects the sign. Thus the same disjunction is realized by either comparison at side six, even on concise symmetric inputs, and it does not reduce to $\operatorname{And}(A)$ by the case $k=1$ of the lemma. Finally padding an arbitrary ordinary six-cube once absorbs all three determinant corrections.

The strictness is for many-one reductions. Singleton membership tests and finite positive formulas always compute one another with unrestricted Turing reductions. The two unrestricted comparison problems on this field thus agree in Turing degree as well. This completes Theorem~\ref{th:degree}.

\section[Cost of disjunction]{The least number of ternary summands for disjunction}\label{minimal}
The size in Section~\ref{realize} comes from using all subsets of a clause list. We can measure this cost exactly if a single pair has to work across a family of fields. The assertion concerns arbitrary changes of basis on the two direct sums. Parameters need not be positive rationals, and one can choose the parameters on the two sides independently.

Fix a finite set $J$ of indices in the regular construction and pairwise disjoint, finite nonempty sets
\[
 D_1,\ldots,D_r\subseteq\N\setminus J,\qquad r\ge1.
\]
Take a pair of arrays of the form
\begin{equation}\label{eq:pair}
 T=\bigoplus_{\ell=1}^a \Phi_{m_\ell},
 \qquad
 T'=\bigoplus_{\ell=1}^a \Phi_{m'_\ell},
 \qquad m_\ell,m'_\ell\in F_J^\times,\qquad d=-1.
\end{equation}
Here all summands have side three. Allow multiplicities. Call an index set $B\supseteq J$ successful if these arrays become equivalent over $F_B$. The choice of any one of the four actions in Section~\ref{realize} makes no difference by the scalar centroid calculation, the norm criterion, and the sign correction.

\begin{thm}\label{th:opt}
Suppose $J$ is unsuccessful but each $J\cup D_i$ is successful. Then
\[
 a\ge 2^{r-1}.
\]
The bound is attained even if, for every $B\supseteq J$, success is required to be equivalent to $D_i\subseteq B$ for at least one $i$.

If equality holds, the two multisets of norm classes over $F_J$ have the following description, up to interchanging the two arrays. For some $c\in F_J^\times$ and nonempty $E_i\subseteq D_i$, set $q_i=\prod_{e\in E_i}p_e$. Use the parameters
\[
 c\prod_{i\in I} q_i,\qquad I\subseteq\{1,\ldots,r\},
\]
on opposite sides according to the parity of $|I|$. In the stronger version requiring the specified equivalence for all $B$, equality forces $E_i=D_i$ for every $i$.
\end{thm}

\subsection{Which classes disappear under extension?}
Write $V_J=F_J^\times/N_{-1}(F_J)$, with additive notation. Since squares are norms, $V_J$ is a vector space over $\mathbb F_2$. For $e\notin J$ let $v_e$ be the class of $p_e$.
\begin{lem}\label{lem:kernel}
The $v_e$ are independent, and for $B\supseteq J$,
\[
 \ker\bigl(V_J\longrightarrow V_B\bigr)
 =\bigoplus_{e\in B\setminus J}\mathbb F_2v_e .
\]
\end{lem}
\begin{proof}
Independence follows from Proposition~\ref{pr:norm}. The right side lies in the kernel by construction. For the converse it suffices to use a finite $B$, since a witness has finite support. Let $m\in F_J^\times$ be a norm over $F_B$. Set $E=F_J(i)$, and take
\[
 R=E[z_e^{\pm1}:e\in B\setminus J].
\]
With the conjugation $\sigma$ from Section~\ref{field}, write $m=h\sigma(h)$ in the fraction field of $R$. The divisor of $h$ in this unique factorization domain has zero coordinate at a fixed prime and opposite coordinates at exchanged primes, since $m$ is a unit. On each exchanged pair choose a generator of one prime and use the indicated signed power of this generator in a product $g$. Then $h/(g/\sigma(g))$ is a unit and has the same norm as $h$. Such a unit is a monomial with coefficient in $E^\times$. Taking its norm writes $m$ as an element of $N_{-1}(F_J)$ times powers of the new primes. Reduction modulo squares proves the formula.
\end{proof}

\subsection{Signed multiplicities}
We record the counting step over the integers. Using integer signs matters since the entries are multiplicities of actual summands. The support estimate also occurs in the theory of eigenfunctions of Hamming graphs \cite{VV}. Indeed one can enlarge all alphabets to the same size and extend the function by zero. Zero sums along lines imply that the sum over neighbors of a vertex is $-r$ times its value, by adding the contributions along the $r$ axes. We give the short integral argument including the equality case.
\begin{lem}\label{lem:array}
Let $f$ be a nonzero integer-valued array on a finite Cartesian product $X_1\times\cdots\times X_r$ with $r\ge1$. Suppose that summing along any line parallel to a coordinate axis gives zero. Then
\[
 \sum_x |f(x)|\ge 2^r.
\]
Equality holds exactly for the two signs of a product
\[
 f(x_1,\ldots,x_r)=
 \pm\prod_{i=1}^r\left(\mathbf1_{x_i=u_i}-\mathbf1_{x_i=w_i}\right),
 \qquad u_i,w_i\in X_i,\quad u_i\ne w_i.
\]
\end{lem}
\begin{proof}
For one factor there must be both a positive and a negative entry, giving the bound and the equality condition. Otherwise slice by the last coordinate. Each nonzero slice satisfies the same hypotheses in $r-1$ dimensions. At least two are nonzero since the sum of the slices is the zero array. Induction gives the bound. Equality requires exactly two nonzero slices, opposite to each other, each attaining equality one dimension lower. The converse follows by multiplying out.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:opt}]
Use the finitely supported integer function on $V_J$ given by
\[
 f(v)=\#\{\ell:[m_\ell]=v\}-\#\{\ell:[m'_\ell]=v\}.
\]
The failure over $F_J$ means $f\ne0$, because equivalence is equality of multisets of classes. More generally success over $F_B$ means the sum of $f$ on each coset of the kernel in Lemma~\ref{lem:kernel} is zero. Indeed two classes have the same image exactly when their difference belongs to that kernel.

Put $W_i=\langle v_e:e\in D_i\rangle$ and $W=\bigoplus_i W_i$. Each coset of $W$ is, after choosing an origin, a copy of the Cartesian product of the $W_i$. Success over each $F_{J\cup D_i}$ gives the zero line sums on that product. Apply Lemma~\ref{lem:array} on any coset with a nonzero entry. Counting the available parameters yields
\[
 2^r\le \sum_{v\in V_J}|f(v)|\le 2a.
\]
At equality there is exactly one nonzero coset and no cancellation of common parameters modulo norms. The equality description of the array allows the origin to be shifted by $(u_1,\ldots,u_r)$. The shift can be represented by multiplication of the parameters by a common $c$, and $w_i-u_i\ne0$ is the sum of the basis elements of a unique nonempty $E_i\subseteq D_i$. This gives precisely the claimed description.

For a pair in this description, adding all coordinates of one $E_i$ permits a matching by toggling $i$. If no $E_i$ is contained in $B$, distinct subsets of the $r$ positions still give distinct classes over $F_B$. In fact a position on which the subsets differ supplies a missing prime by disjointness and Lemma~\ref{lem:kernel}. Consequently the pair is successful exactly when some $E_i$ is contained in $B$. Taking all $E_i=D_i$ gives attainment for the stronger requirement. If any $E_i$ is proper, $B=J\cup E_i$ violates that requirement.
\end{proof}

\begin{ex}
For three independent single-index tests the smallest pair in \eqref{eq:pair} has four summands on each side. If the primes are $p,q,s$, one choice of the two lists is
\[
 (1,pq,ps,qs)\qquad\text{and}\qquad(p,q,s,pqs).
\]
A comparison after adding the conic for $q$ can match $1$ to $q$, $pq$ to $p$, $ps$ to $pqs$, and $qs$ to $s$. The same reasoning for the other primes uses different matchings. There is no matching over the initial field. The theorem permits arbitrary parameters in that initial field and shows that three summands cannot have the required successes and failure.
\end{ex}

The simultaneous quantifier is essential to this size statement. In the hierarchy proof a reduction acts on codes for a fixed field. It may use all computable information available in that presentation. Theorem~\ref{th:opt} makes no size claim for such general reductions, nor for tensor families outside \eqref{eq:pair}.

\end{document}